\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}

\usepackage[a4paper,top=25mm,bottom=26mm,left=28mm,right=28mm,headheight=15pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,fancyhdr,titlesec,enumitem}
\definecolor{ink}{HTML}{182D40}
\definecolor{tealblue}{HTML}{005E68}
\usepackage[pdfencoding=auto,psdextra,colorlinks=true,linkcolor=tealblue,urlcolor=tealblue,citecolor=tealblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Local polynomial phases of the Liouville function on compact coefficient sets},pdfauthor={Brice Pouly},pdfsubject={Local Fourier uniformity, prescribed slopes and rational sections}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .6ex minus .3ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .4ex minus .3ex}{.85ex}
\newtheoremstyle{noteTh}{8pt}{8pt}{\itshape}{}{\bfseries}{.}{.45em}{}
\theoremstyle{noteTh}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.6em}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Rat}{\mathcal R}
\newcommand{\Irr}{\mathcal U}
\newcommand{\E}{\mathbb E}

\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}

\newcommand{\LL}{\mathcal L}
\newcommand{\J}{\mathcal J}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\pav}{\mathop{\mathbb E}\nolimits^{*}_{p}}

\newcommand{\eps}{\varepsilon}

\newcommand{\Tors}{\mathbb Q/\mathbb Z}
\newcommand{\op}{\operatorname}

\DeclareMathOperator{\Rea}{Re}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\allowdisplaybreaks[2]
\hypersetup{pdfinfo={DOI={10.5281/zenodo.25165502}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink} Local polynomial phases of the Liouville\\[3pt]
  function on compact coefficient sets\par}
  \vspace{9pt}
  {\large Brice Pouly\textsuperscript{*}\par}
\end{center}
\begingroup\renewcommand{\thefootnote}{\fnsymbol{footnote}}\footnotetext[1]{Prepared with AI assistance.}\endgroup
\begin{abstract}
On each short block, choose a polynomial phase after seeing the Liouville signs. Which compact sets of coefficients force the mean of the resulting maxima to vanish? For logarithmic averages we give an exact criterion. A degree is relevant if fixing all higher coefficients at rational values leaves a section of positive volume. Each relevant degree requires one test with free lower coefficients and an irrational leading coefficient in a fixed compact set of positive measure. We also prove that vanishing in the iterated limit persists when the block length and the averaging endpoint vary together, even for shrinking neighbourhoods of the compact set. For ordinary averages we obtain cancellation at every growing length when a common continuous function of the higher coefficients prescribes the slope in the local variable. This includes all monomials \(\alpha h^k\), \(k\ge2\). Finally we determine the conditional joint law of the leading coefficients of large correlations across degrees and residue classes. The unrestricted arithmetic tests remain open.
\end{abstract}

\section{How much freedom can the slope have?}\label{main}
Write \(\lambda(n)=(-1)^{\Omega(n)}\), where prime factors are counted with multiplicity, and \(e(t)=\exp(2\pi i t)\). After seeing each block, choose a frequency \(\alpha\) on the circle \(\T=\mathbb R/\Z\). Can a quadratic phase chosen this way retain a positive average correlation? In fact, for every fixed degree \(k\ge2\),
\begin{equation}\label{monomial}
 \lim_{H\to\infty}\ \sup_{X\ge H}
 \frac1X\sum_{n=1}^{X}\max_{\alpha\in\T}
 \left|\frac1H\sum_{h=1}^H\lambda(n+h)e(\alpha h^k)\right|=0
 .
\end{equation}
Allowing an independent slope \(\beta h\) already includes the open linear problem by setting \(\alpha=0\). Yet the entire curve \(\alpha h^2+\sin(2\pi\alpha)h\) still gives cancellation.

The distinction first appears when two blocks overlap. At displacement \(h\) in the later block, the two quadratic phases differ by
\[
  \alpha_n(t+h)^2-\alpha_{n+t}h^2
  =(\alpha_n-\alpha_{n+t})h^2+2t\alpha_n h+\alpha_nt^2 .
\]
The later choice cannot change \(2t\alpha_n\). Repeated agreement on overlaps therefore restricts \(\alpha_n\). For a curved graph the later choice \emph{does} change the slope difference. We will first detect an integer combination of the translated coefficients in which the slope occurs, then recover the extra precision needed to use a fixed-frequency estimate.

\subsection{Blocks and averages}
Throughout, \(h\) measures distance from the left endpoint. For instance, \(\alpha(n+h)^2\) has local slope \(2n\alpha\), so a fixed rule in the global variable can become a different rule on every block. For a compact \(C\subset\T^k\) put
\[
 P_a(h)=\sum_{j=1}^k a_j h^j,\qquad
 M_{H,k}(n,C)=\max_{a\in C}\left|\frac1H\sum_{h=1}^H\lambda(n+h)e(-P_a(h))\right|.
\]

Empty maxima are zero. Here \(n,H,X\) are integers with \(n\ge0\), \(H,X\ge1\). Write \(m_s\) for Haar probability on \(\T^s\), \(m=m_1\), \(\Rat=\Tors\), \(\Irr=\T\setminus\Rat\), and \(\|x\|_\T\) for distance to zero. Our three averages are
\[
 \E_X^{\rm log}u=\frac{\sum_{n=1}^X u(n)/n}{\sum_{n=1}^X 1/n},
 \qquad \E_X^{\rm C}u=\frac1X\sum_{n=1}^Xu(n),
 \qquad \E_X^{\rm dy}u=\frac1X\sum_{n=X}^{2X-1}u(n).
\]
We call the last two ordinary averages. In every logarithmic assertion we may also average over a fixed sequence of windows \((U_i,V_i]\) of positive harmonic mass with \(1\le U_i<V_i\) and \(\log(V_i/U_i)\to\infty\), normalising by the harmonic mass of the window. In that case \(i\) replaces \(X\) as limit parameter. For any one choice let
\[
 \A_{H,k}(C)=\limsup_{X\to\infty}\E_X M_{H,k}(n,C),\qquad
 \LL_k=\lim_{H\to\infty}\A_{H,k}(\T^k).
\]

All limits and tests below refer to the chosen average, including the chosen window sequence when applicable. For the full torus the limit exists by splitting a long block into shorter ones and translating the polynomial. A general \(C\) can change under translation, so we distinguish upper and lower limits in \(H\).

\begin{thm}[A common rule for the slope]\label{fixed}
Fix \(k\ge2\), \(b\in\Z\setminus\{0\}\) and a nonempty family \(\mathcal F\) of continuous functions \(F:\T^{k-1}\to\T\) with a common modulus of continuity for the maximum metric. Put
\[
 C_F(\Delta)=\{a\in\T^k:\ \|ba_1-F(a_2,\ldots,a_k)\|_\T\le\Delta\}
 \qquad(\Delta\ge0).
\]
As \(H\to\infty\) and \(\Delta\to0\), for each ordinary average
\[
 \sup_{X\ge H}\sup_{F\in\mathcal F}\E_X M_{H,k}(n,C_F(\Delta))\longrightarrow0.
\]
For every logarithmic average, \(\sup_{F\in\mathcal F}\A_{H,k}(C_F(\Delta))\to0\).

If the common modulus is \(At^\tau\), \(A\ge1\), \(0<\tau\le1\), set \(Y_\tau=\min(H^\tau,\Delta^{-1})\), with \(1/0=+\infty\). For \(10\le Y_\tau\le H\le X\) and some \(\gamma=\gamma(k,\tau)>0\), the ordinary averages satisfy
\begin{equation}\label{fixedest}
 \sup_{F\in\mathcal F}\E_X M_{H,k}(n,C_F(\Delta))
 \ll_{k,b,A,\tau}
 \left(\frac{\log\log Y_\tau}{\log Y_\tau}+\frac1{(\log X)^{1/700}}\right)^{\gamma}.
\end{equation}
In the logarithmic case, \(\sup_{F\in\mathcal F}\A_{H,k}(C_F(\Delta))\ll_{k,b,A,\tau}Y_\tau^{-\gamma}\) for \(Y_\tau\ge10\).
\end{thm}

One \(F\) applies to all origins in an average. The coefficients may change at each origin. Allowing a different \(F\) at each origin would already give all linear frequencies by choosing constant functions. With \(b=1\) and \(F=0\) the theorem covers \emph{every} polynomial with zero linear term. More generally, an integral relation \(v\cdot a=\beta\) with \(v_1\ne0\) gives the rule \(b=v_1\), \(F=\beta-\sum_{i\ge2}v_i a_i\). Thus \eqref{monomial} holds with \(h^k\) replaced by any fixed \(P(h)=\sum p_i h^i\in\Z[h]\) of degree \(k\ge2\). Use \(p_k a_1-p_1 a_k=0\) and ignore the constant phase.

\paragraph{The monomial in three steps.}
Suppose \eqref{monomial} fails. Along a subsequence, a positive proportion of the origins have a maximum at least some fixed \(\delta>0\). Call them good. Group them in strings of \(H\) consecutive origins, padding the last string. In each dense string, align the sums and apply Cauchy--Schwarz on the union of the blocks, of length at most \(2H\). As Lemma~\ref{pivot} shows, a positive proportion of the origins \(n\) then have \(\gg_\delta H\) shifts \(t>0\) giving a large exponential sum on the overlap. Its phase is \(\alpha_n(t+h)^k-\alpha_{n+t}h^k\).

The linear coefficient is \(k\alpha_n t^{k-1}\). The inverse Weyl estimate, followed by a choice of a frequent denominator, gives
\[
 \|q k\alpha_n t^{k-1}\|_\T\ll_{k,\delta}H^{-1}
 \quad\text{for }\gg_{k,\delta}H\text{ shifts},\qquad 1\le q\ll_{k,\delta}1.
\]
Vinogradov's recurrence lemma in \(t\) gains the radius \(H^{-1}\) in addition to the natural scale \(H^{-(k-1)}\). Thus \(\alpha_n=a/r+O_{k,\delta}(H^{-k})\) modulo one with \(r\ll_{k,\delta}1\).

The rational part is periodic. The error in the phase has bounded derivative in \(h/H\), so it can be frozen on a fixed number of subintervals chosen in terms of \(k,\delta\). Fourier expansion of the periodic part leaves a common finite list of linear frequencies on pieces of length comparable to \(H\). Summing the estimate of Matomäki, Radziwiłł and Tao \cite[Theorem~1.3]{MRT} over that list contradicts the positive proportion. Section~\ref{overlap} gives the estimates, including the cost of freezing for a general \(F\).

\subsection{Restricting the slope to a set}
Suppose that the higher coefficients are completely free. A positive-measure set of slopes then detects vanishing on the whole torus. Since the sign is real, a set and its reflection give the same maximum. Integer-valued polynomials give a second symmetry.
\begin{thm}[A positive-measure test]\label{slopetest}
For any of the three averages, \(k\ge1\) and compact \(D\subset\T\), let
\[
 \ell_k=\operatorname{lcm}(1,\ldots,k),\qquad d_k(D)=m\big(\ell_k(D\cup(-D))\big),
\]
where multiplication denotes the image on the circle. Then
\begin{equation}\label{slopelb}
 d_k(D)\LL_k\le\liminf_H\A_{H,k}(D\times\T^{k-1})
 \le\limsup_H\A_{H,k}(D\times\T^{k-1})\le\LL_k .
\end{equation}
For logarithmic averages the middle quantities vanish if \(m(D)=0\).
\end{thm}
For \(k=1\) the comparison, including the existence of the limit, is \cite[Theorem~1.1]{Linear}. The logarithmic null-set conclusion in this degree is due to Kanigowski, Lemańczyk, Richter and Teräväinen (KLRT) \cite[Corollary~1.1]{KLRT} for initial segments. In higher degrees one must retain the full maximum even when the highest coefficients are rational. The lower bound uses no ordinary two-point estimate.

\subsection{Which sections matter?}
For $1\le s\le k$ and $b\in\Rat^{k-s}$ let
\[
 C_b=\{a\in\T^s:(a,b)\in C\},\qquad
 \J(C)=\{s:m_s(C_b)>0\text{ for some }b\in\Rat^{k-s}\}.
\]
The empty tail gives $C_\varnothing=C$. Fix, once for all, any compact $K_*\subset\Irr$ of positive measure. One example is obtained by deleting from $[1/8,3/8]$ the open arcs of radii $2^{-j-5}$ about the $j$th rational point of the circle, \(j\ge1\). This removes at most \(1/16\) in length and leaves at least \(3/16\). Set
\[
 T_s=\lim_{H\to\infty}\A_{H,s}(\T^{s-1}\times K_*).
\]
This choice tests the irrational part of the leading coefficient. The existence of $T_s$ and $\LL_s$ follows from block subadditivity.

\begin{thm}[Rational sections]\label{sections}
For logarithmic averages and every compact $C\subset\T^k$,
\begin{equation}\label{class}
 \limsup_H\A_{H,k}(C)=0
 \quad\Longleftrightarrow\quad T_s=0\ \text{for every }s\in\J(C).
\end{equation}
If \(q\) is a positive integer with \(q b=0\) in \(\T^{k-s}\), then for all three averages
\begin{equation}\label{slicelb}
 \liminf_H\A_{H,k}(C)\ \ge\ q^{-1/2}\,m_s(C_b)\,T_s.
\end{equation}
For the empty tail take $q=1$. The vanishing tests are independent of $K_*$. Section~\ref{besttail} gives a sharper factor for each tail.
\end{thm}

The equivalence concerns vanishing. For a general compact \(C\) we do not claim convergence in \(H\). For all three averages a positive upper limit forces a positive lower limit. Theorem~\ref{fullcriterion} includes the extra ordinary tests. Which \(T_s\) vanish for \(\lambda\) remains open.

\paragraph{Reading the criterion in degree two.}
The only volumes to check are the area of \(C\) and the lengths of its horizontal sections at rational heights.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Restriction & \(\J(C)\) & Required logarithmic tests\\
\midrule
\(a_2=a_1\) & \(\varnothing\) & None\\
\(a_2=1/3\), \(a_1\) free & \(\{1\}\) & \(T_1=0\)\\
\(a_2\in K_*\), \(a_1\) free & \(\{2\}\) & \(T_2=0\)\\
\(a_1\in D\), \(m(D)>0\), \(a_2\) free & \(\{1,2\}\) & \(T_1=T_2=0\)\\
\bottomrule
\end{tabular}
\end{center}
The diagonal and the horizontal circle both have area zero. At each rational height the diagonal leaves a point, whereas the circle at height \(1/3\) leaves every slope. In the last row the two tests together are equivalent to \(\LL_2=0\) by applying the theorem to the full square.

\begin{cor}[One coefficient restricted]\label{onecoeff}
Use logarithmic averages. Let $C=\{a\in\T^k:a_j\in D\}$ with $D$ compact.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $m(D)=0$ and $D\cap\Rat=\varnothing$, then $\A_{H,k}(C)\to0$.
\item If $m(D)=0$ and $D\cap\Rat\ne\varnothing$, then $\A_{H,k}(C)\to0$ if and only if $\LL_{j-1}=0$, with $\LL_0=0$.
\item If $m(D)>0$, vanishing is equivalent to $T_s=0$ for $j\le s\le k$, together with $\LL_{j-1}=0$ if $D$ contains a rational.
\end{enumerate}
\end{cor}
Indeed, for $s\ge j$ the section has measure $m(D)$, and for $s<j$ a full section exists exactly when $D$ contains a rational. Apply Theorem~\ref{sections} also to the full cube of dimension $j-1$. When \(j<k\), all coefficients above \(j\) remain free. For \(j=k\ge2\) and a compact \(D\) of irrationals, \eqref{powerbd} also bounds the limiting mean by \(O_{k,\eps}(m(D)^{1/(2k)-\eps})\) for \(0<\eps<1/(2k)\).

More generally, a graph \(a_2=\phi(a_1)\) with \(\phi\) continuous has area zero. For logarithmic cancellation it suffices that each rational level set of \(\phi\) have measure zero, even when some irrational level sets have positive measure.

\paragraph{A null set with every slope available.}
Translate the middle-thirds Cantor set on the circle so that the translate \(K\) contains no rational. Almost every translation works, since the forbidden translations form a countable union of null sets. The compact \(C=\T\times K\) has uncountably many horizontal circles and \(\J(C)=\varnothing\). Every allowed height leaves every slope free. Adding just \(\T\times\{1/3\}\) leaves the area zero but changes \(\J(C)\) to \(\{1\}\). The logarithmic problem then becomes equivalent to the full linear one.

\subsection{Varying the length and the averaging range}\label{varyintro}
At fixed \(H\), passing to a limit law in \(X\) retains every coefficient in the maximum. For a quadratic, perturbing the leading coefficient by \(1/H\) adds \(h^2/H\) to the phase. Even a perturbation tending to zero can therefore change the exponential by order one. We can nevertheless control the effect on vanishing.

Write \(C^{[\epsilon]}=\{a:\dist(a,C)\le\epsilon\}\) for the closed neighbourhood in the maximum metric, with \(\varnothing^{[\epsilon]}=\varnothing\).
\ifdim\dimexpr\pagegoal-\pagetotal\relax<5\baselineskip\newpage\fi
\begin{thm}[Varying lengths and shrinking neighbourhoods]\label{vary}
Fix any one of the averages in Section~\ref{main}, including a fixed sequence of logarithmic windows, and a compact \(C\subset\T^k\). Then
\[
 \limsup_{H\to\infty}\A_{H,k}(C)=0
 \quad\Longleftrightarrow\quad
 \lim_{\substack{H\to\infty\\ \epsilon\to0^+}}\ 
       \sup_X \E_X M_{H,k}(n,C^{[\epsilon]})=0.
\]
The supremum runs over all positive integer endpoints or all indices of the chosen sequence of windows. There is no restriction on the ratio of \(H\) to the endpoint.
\end{thm}

For instance the Cantor example still gives logarithmic cancellation when \(a_2\) is allowed within \(1/\log H\) of \(K\), even though this neighbourhood contains rationals at every length. A fixed rational height costs a linear test. Here no rational of bounded denominator can persist. Section~\ref{movingproof} also deduces qualitative cancellation for Theorem~\ref{fixed} uniformly over all endpoints and slope rules.

\subsection{Integer-valued polynomials strengthen the constants}\label{aliases}
Define the finite subgroup
\[
 \Lambda_k=\{v\in\T^k:P_v(h)=0\bmod1\text{ for every }h\in\Z\},
 \qquad C^\sharp=(C\cup(-C))+\Lambda_k.
\]
One has $M_{H,k}(n,C)=M_{H,k}(n,C^\sharp)$ for every block. Indeed $\lambda$ is real and the added polynomials take integer values. The vectors of coefficients of $\binom{h}{i}$, $1\le i\le k$, generate $\Lambda_k$ modulo integers. This follows by the Newton expansion of any integer-valued polynomial with zero constant, since its forward differences at zero are integers. The leading projection of $\Lambda_k$ is $(1/k!)\Z/\Z$. Its linear projection is $(1/\ell_k)\Z/\Z$, since the coefficient of $h$ in $\binom{h}{i}$ is $(-1)^{i-1}/i$ and $\ell_k=\operatorname{lcm}(1,\ldots,k)$.

If \(E=D\cup(-D)\), then \(E+(1/\ell_k)\Z/\Z\) is the inverse image of \(\ell_k E\) under multiplication by \(\ell_k\), a map preserving Haar probability. This proves the passage from \(m(E)\) to \(d_k(D)\) in \eqref{slopelb} once the former bound is known. In degree two adding \((h^2-h)/2\) moves the slope by half a turn. In degree four any closed arc of length \(1/12\) already gives the full maximum \emph{on each block}. Likewise \eqref{slicelb} holds for any section of \(C^\sharp\). Its index set is unchanged, since the enlargement uses finitely many rational shifts and reflection. In degree \(s\) the corresponding enlargement of a leading set \(D\) gives the volume factor \(m(s!(D\cup(-D)))\).

\subsection{Earlier results and the route to the criterion}
The numbering below refers to the listed arXiv versions when available.

\paragraph{Which parameters can move?}
El Abdalaoui, Lemańczyk and de la Rue \cite[Theorem~5]{EALR} treat a fixed polynomial in the global variable with irrational leading coefficient on average over short intervals of length \(H=o(X)\), \(H\to\infty\). Matomäki, Radziwiłł and Tao \cite[Theorem~1.3]{MRT} give an estimate uniform in a single linear frequency chosen before averaging. Matomäki, Radziwiłł, Tao, Teräväinen and Ziegler (MRTTZ) \cite[Corollary~1.1, Remark~1.2 and Theorem~1.8]{MRTTZ} allow every polynomial of bounded degree on each block at \(H=X^\theta\), \(0<\theta<1\), and down to lengths \(\exp((\log X)^{5/8+\eps})\). For linear phases see Walsh \cite[Theorem~1.1]{Walsh} and Pilatte \cite[Theorem~1.2]{Pilatte}, the latter reaching \(\exp((\log X)^{2/5+\eps})\). These growing lower cutoffs preclude taking \(X\) to infinity at fixed \(H\).

For local monomials KLRT \cite[Theorem~1.5 and (1.12)]{KLRT} allow compact frequency sets of upper box dimension below \(1/k\) in the iterated limit, with ordinary endpoints in a set of logarithmic density one. Formula~\eqref{monomial} allows the whole circle and every \(X\ge H\). With all lower coefficients free, \cite[Corollary~1.7]{KLRT} gives logarithmic cancellation for a countable compact set of irrational leading coefficients. Corollary~\ref{onecoeff} allows an arbitrary compact null set of irrationals. Translation preserves this leading-coefficient restriction but changes the monomial family.

\paragraph{Comparing two phases.}
The linear coefficient \(k\alpha_n t^{k-1}\) in the monomial argument is the one-variable instance of the calculation in Krause's discrete Stein--Wainger theorem \cite[\S4.1, proof of Lemma~4.4]{Krause}. In both calculations the later phase has no linear term. With a curved slope rule it can change that coefficient. Section~\ref{overlap} recovers an integer character involving the slope and then uses recurrence a second time. Krause's simultaneous Wiener--Wintner theorem \cite[Theorem~1.2]{KrauseWW} gives pointwise convergence for each polynomial vanishing to order two on one common full-measure set. A maximiser here may also vary with the block length.

\paragraph{Sections and distributions.}
In degree one KLRT \cite[Theorems~1.2 and~4.1]{KLRT} treat sets with interior and also a positive-measure test with Dirichlet twists. The untwisted comparison is \cite[Theorem~1.1]{Linear}. It also gives the expected count of spectral atoms conditional on their masses, and the mean atomic mass on frequency sets \cite[Theorem~4.1]{Linear}. Equal mean counts can mask different dependencies. For independent uniform \(U,V\), the lists \((U,2U)\) and \((U,V)\) have identical mean counts in every arc. Theorem~\ref{marked} gives the joint distribution of the positions conditional on list lengths, amplitudes and the values of all rational relations within each degree.

There is a shorter path to Theorem~\ref{sections}. Section~\ref{profiles} locates individual leading coefficients. In Section~\ref{lowerproof} division by primes spreads those coefficients around the circle and translation distributes the lower ones. These two steps give the lower bound. For the converse, only the one-list estimate of Section~\ref{oneintensity} is needed from the distribution argument. One may then go directly to Section~\ref{upperproof}, which follows a single polynomial through many overlapping blocks. Section~\ref{models} separates the tests in a class of stationary sign processes.

\section{Overlapping blocks with a constrained slope}\label{overlap}

For $P(u)=a_0+\cdots+a_ku^k$ write
\[
 D_iP(t)=\sum_{j=i}^k\binom ji a_jt^{j-i}.
\]

Thus \(P(t+h)=\sum_{i=0}^k D_iP(t)h^i\) modulo one. We need two different precisions for the coefficients. A large sum gives the natural scale \(H^{-i}\). Frequent visits to a short arc give the arc length as an extra factor.

\subsection{Two estimates for polynomial phases}\label{weyl}
Write \(B_k(\delta)\) for a bound of the form \(C_k\delta^{-C_k}\) for \(0<\delta<1/2\). The constants can increase from one use to the next.

\paragraph{(a) A large sum.}
If $I\subset[1,H]$ is an interval of integers and $|\sum_{h\in I}e(P(h))|\ge\delta H$, there is $1\le q\le B_k(\delta)$ with
$\|qa_i\|_{\T}\le B_k(\delta)H^{-i}$ for $1\le i\le k$. This follows from \cite[Proposition 4.3]{GT} applied after shifting $I$ to start at one. Indeed $|I|\ge\delta H$ and the Lipschitz test $e$ detects failure of $c\delta$-equidistribution for a small absolute $c$. Clear the binomial denominators by $k!$ and translate back. The coefficient of order $j\ge i$ then costs at most $O_k(H^{j-i})$ times its error at order $j$.

\paragraph{(b) A small target.}
Suppose \(H\ge B_k(\delta)\) and \(\|P(t)\|_\T\le\eta\) for at least \(\delta H\) integers \(1\le t\le H\). Then either \(\delta\ll_k\eta\) or
\begin{equation}\label{vin}
 \|qa_j\|_\T\le B_k(\delta)\eta H^{-j}\quad(1\le j\le k)
 \qquad\text{for some }1\le q\le B_k(\delta).
\end{equation}
This is the large-\(H\) form of Vinogradov's lemma \cite[Lemma~4.5]{GT}, \cite[Lemma~2.3]{MRSTT}. We give the short argument for the extra precision, since it is used twice below.

Set \(N=\lceil16/\delta\rceil\) and
\[
 K_N(x)=\left|N^{-1}\sum_{l=1}^N e(lx)\right|^2
       =\sum_{|m|<N}\frac{N-|m|}{N^2}\,e(mx).
\]
Its weights sum to one and \(K_N(x)\ge4/\pi^2\) when \(\|x\|_\T\le1/(4N)\), by the sine formula. Assume \(\eta\le1/(4N)\), since otherwise the first alternative holds. Averaging \(K_N(P(t))\) shows that the absolute mean of \(e(mP(t))\) is at least \(\delta/4\) for some \(0<|m|<N\). Indeed the constant coefficient is only \(1/N\).

Apply (a) and include \(|m|\) in the denominator. We can write \(P(t)=R(t)+V(t/H)\) modulo one, with \(qR\in\Z[t]\), \(q\le B_k(\delta)\) and all coefficients of the real polynomial \(V\) bounded by \(B_k(\delta)\). Use a bounded lift of the constant term. Among the hits choose one residue class modulo \(q\) and then one integer nearest to \(R_0+V(t/H)\), where \(R_0\in[0,1)\) is the fixed representative of \(R\) on this class. There are at most \(B_k(\delta)\) possibilities. Hence
\[
 |V(t/H)-c|\le\eta\qquad\text{at }M\ge H/B_k(\delta)\text{ points}
\]
for a single real \(c\). Choose \(H\) large enough in terms of \(\delta,k\) that \(M\ge 2k+2\). Taking \(k+1\) evenly spaced ranks in this ordered list gives nodes \(t/H\) separated by at least \(M/(2kH)\). Lagrange interpolation of \(V-c\) bounds each coefficient by \(O_k((H/M)^k\eta)\). This proves \eqref{vin}, including \(\eta=0\). The length condition supplies the interpolation nodes.

\subsection{Choosing many overlaps}
We use the comparison on intersections from the polynomial large sieve of MRTTZ \cite[Proposition~3.3, especially (34)]{MRTTZ}. That proposition finds two equivalent phases in a sufficiently long list. We keep many forward shifts at each of many origins, since a single shift does not suffice for the recurrence argument.
\begin{lem}[Many nearby origins]\label{pivot}
Let $|u|\le1$ on a string long enough for blocks of length $H$ starting just after $H$ consecutive origins. At $M\ge\delta H$ origins $n$ choose polynomials $P_n$ of degree at most $k$ such that
\[
 \left|H^{-1}\sum_{h=1}^H u(n+h)e(-P_n(h))\right|\ge\delta .
\]
When $H\ge B_k(\delta)$, at least $H/B_k(\delta)$ of these origins $n$ each have at least $H/B_k(\delta)$ positive shifts $t<H$ to another chosen origin, for which a common integer $1\le q_n\le B_k(\delta)$ satisfies
\begin{equation}\label{closeness}
 \big\|q_n(D_iP_n(t)-D_iP_{n+t}(0))\big\|_\T\le B_k(\delta)H^{-i}
 \qquad(1\le i\le k).
\end{equation}
\end{lem}
\begin{proof}
Adjust the constants of $P_n$ so the sums are real nonnegative. Put
$v_n(j)=\ind_{n<j\le n+H}e(P_n(j-n))$ on the union of the blocks. With counting measure, Cauchy--Schwarz gives
\[
 \sum_{n,m}|\langle v_n,v_m\rangle|
 \ge\Big\|\sum_n v_n\Big\|_2^2
 \ge \frac{(\delta HM)^2}{2H}.
\]
The diagonal costs $HM$. After discarding it, taking the half with $m>n$, and discarding entries below $\delta^2H/16$, there remain $\gg\delta^2M^2$ pairs. Each row has at most $H$ entries, so $\gg\delta^4 H$ rows have $\gg\delta^4 H$ of these pairs, with suitable absolute constants. For $m=n+t$ the inner product, up to conjugation, is the sum of $e(P_n(t+h)-P_m(h))$ for $1\le h\le H-t$. Apply (a), then keep a most frequent denominator in each row.
\end{proof}

\subsection{Detecting a character involving the slope}
Write $P_n(h)=\sum_{j=0}^k a_{j,n}h^j$. Suppose every chosen nonconstant vector belongs to $C_F(\Delta)$. In the Hölder case let $B(\delta)=C_{k,b,A,\tau}\delta^{-C_{k,\tau}}$ denote a bound, with constants that can change at each occurrence. We may assume $Y_\tau$ larger than a suitable $B(\delta)$, the complementary range being trivial in the final estimate.

For a row \(n\) in Lemma~\ref{pivot} write \(D_i(t)=D_iP_n(t)\) and $D'(t)=(D_2(t),\ldots,D_k(t))$. By \eqref{closeness}, for each of the selected shifts the coefficients at $n+t$ differ from $(D_i(t))_{i=1}^k$ by a rational vector of denominator $q_n$ plus errors of size at most $B(\delta)H^{-i}$. Keep the most frequent such vector $r=(r_1,r')$. At a proportion $\eta\ge 1/B(\delta)$ of $1\le t\le H$ we have
\begin{equation}\label{graphhit}
 \left\|b(D_1(t)+r_1)-F(D'(t)+r')\right\|_\T
 \le \Delta+B(\delta)(H^{-1}+H^{-2\tau}) \le B(\delta)/Y_\tau .
\end{equation}
The term $H^{-2\tau}$ comes from the errors at orders two and above.

The density of hits alone could detect a relation involving only the higher coefficients. That would leave the slope uncontrolled. To force a nonzero first coordinate apply the kernel \(K_N\) of Section~\ref{weyl}, with \(N=\lceil16/\eta\rceil\), to the full phase on the left of \eqref{graphhit}. We use all \(1\le t\le H\), including those outside the selected set. For \(Y_\tau\) sufficiently large in terms of \(\delta,k,b,A,\tau\), the hits lie within \(1/(4N)\) of zero. As in (b), some \(0<|m|<N\) satisfies
\[
 \left|\E_{1\le t\le H} e(mbD_1(t))\,e(-mF(D'(t)+r'))\right|\ge\eta/4 .
\]
Approximate $x\mapsto e(-mF(x+r'))$ by its convolution with the product of the one-dimensional Fejér kernels $M K_M$. The uniform error is at most
$C_k(A|m|M^{-\tau/2}+M^{-1/2})$. Indeed, inside the box of radius $M^{-1/2}$ use the modulus of continuity. Outside it the product kernel has mass $O_k(M^{-1/2})$ by the geometric sum bound. Choose $M\le B(\delta)$ giving error at most $\eta/8$. The convolution has fewer than $(2M)^{k-1}$ Fourier coefficients, each bounded by one. Hence there exists $w\in\Z^k$, $w_1=mb\ne0$, $\|w\|_\infty\le B(\delta)$, such that
\[
 \left|\E_{1\le t\le H}e\left(\sum_{i=1}^k w_iD_i(t)\right)\right|\ge 1/B(\delta).
\]

\paragraph{First approximation.}
By (a), for some $1\le Q\le B(\delta)$,
\begin{equation}\label{triangular}
 \left\|Q\sum_{i=1}^{k-\ell} w_i\binom{i+\ell}{i}a_{i+\ell,n}\right\|_\T
 \le B(\delta) H^{-\ell}\qquad(1\le\ell<k).
\end{equation}
The system has triangular form with diagonal $Q(\ell+1)w_1\ne0$. Starting at $\ell=k-1$, solve successively for $a_{k,n},\ldots,a_{2,n}$. At step $\ell$ already determined terms have errors $O(B(\delta)H^{-\ell-1})$. Thus
\[
 a_{j,n}=u_j+O(B(\delta)H^{1-j})\pmod1\qquad (2\le j\le k)
\]
for rational $u_j$ of common denominator $\le B(\delta)$. The denominator bound follows by multiplying the absolute diagonal entries, since the system has integer entries.

\paragraph{Recovering the missing factor.}
The first approximation allows an error as large as a constant times \(H\) in \(P_n(h)\) at the end of the block. It is much more useful in the translated coefficients of order at least two. For \(i\ge2\) it gives, uniformly for \(1\le t\le H\),
\[
 \left\|D_i(t)-\sum_{j=i}^k\binom ji u_j t^{j-i}\right\|_\T
 \ \le\ B(\delta)\sum_{j=i}^k H^{1-j}H^{j-i}
 \ \le\ B(\delta)H^{1-i}.
\]
Thus the argument of \(F\) in \eqref{graphhit} is within \(B(\delta)/H\) of one of at most \(B(\delta)\) rational vectors. Retain the most frequent of them among the hits. On at least \(H/B(\delta)\) shifts we have
\[
 \|bD_1(t)-\theta\|_\T\le B(\delta)/Y_\tau
\]
for a constant $\theta$, by Hölder continuity. Apply (b) to \(bD_1(t)-\theta\) at a density bounded below by \(1/B(\delta)\). For \(Y_\tau\) larger than a suitable power of \(1/\delta\) the alternative in which the density is bounded by a constant times the radius is impossible. Thus for some $1\le Q'\le B(\delta)$,
\[
 \|Q'bj a_{j,n}\|_\T\le B(\delta)Y_\tau^{-1}H^{1-j}
 \qquad(2\le j\le k).
\]
This gives rational approximations with a common bounded denominator and the extra factor $Y_\tau^{-1}$. Also $a_{1,n}$ lies within $B(\delta)/Y_\tau$ of some $\gamma\in G$, where $G$ is the set of solutions of $b\gamma=F(u)$ as $u$ ranges over all rational vectors of denominator $\le B(\delta)$ in $\T^{k-1}$. Indeed use the constraint at $n$ and the first approximations to $(a_{2,n},\dots,a_{k,n})$. 

In particular there is one finite list \(G\) for the entire average. The graph over each rational vector contributes exactly \(|b|\) slopes, and the number of rational vectors of denominator at most \(B(\delta)\) is polynomial in \(B(\delta)\) for fixed \(k\). We obtain
\begin{equation}\label{major}
 \begin{gathered}P_n(h)=a_{0,n}+\gamma h+R_n(h)+E_n(h)\pmod1,\quad \gamma\in G,\\
 qR_n\in\Z[h],\quad q\le B(\delta),\quad
 \sup_{0\le t\le H}|E_n'(t)|\le B(\delta)/Y_\tau .\end{gathered}
\end{equation}
Here \(E_n\) is the real polynomial of errors. Its degree-\(j\) term has derivative bounded by \(jB(\delta)H^{1-j}H^{j-1}/Y_\tau\), which gives the last bound.

\paragraph{Shorter proof for a linear relation.}
For $\|v\cdot a-\beta\|_\T\le\Delta$ with $v_1\ne0$, \eqref{closeness} puts $q_n(\sum v_iD_i(t)-\beta)$ within $B(\delta)(H^{-1}+\Delta)$ of an integer on at least $H/B(\delta)$ shifts. Apply (b) directly to get \eqref{triangular} with $w=v$ and an extra factor $Y_1^{-1}$ on the right, absorbing $q_n$ in $Q$. The triangular argument gives \eqref{major} immediately. One can use a single $\gamma$ satisfying $v_1\gamma=\beta$, incorporating any rational linear term in $R_n$.

\subsection{Reduction to a common linear frequency}
Let $L=\lfloor\sqrt{Y_\tau}\rfloor$. Split the block into intervals of length $L$ and a remainder. Freeze $E_n$ at the start of each interval. Expand the $q$-periodic exponential of $-R_n$ in finite Fourier series, whose coefficients have modulus at most one. Writing $F_{n,L}^u(\gamma)=L^{-1}\sum_{h\le L}u(n+h)e(-\gamma h)$ and $J_0=\lfloor H/L\rfloor$, we get at each such origin
\begin{equation}\label{freezeb}
 \delta\le O_k(B(\delta)L/Y_\tau)+
 \sum_{\gamma\in G}\sum_{q\le B(\delta)}\sum_{\ell=0}^{q-1}\frac1{J_0}\sum_{j=0}^{J_0-1}
 \big|F_{n+jL,L}^u(\gamma+\ell/q)\big|.
\end{equation}
Here \(L/H\le L/Y_\tau\) absorbs the remainder. For fixed \(F,\delta\) the same list of frequencies \(\gamma+\ell/q\) works at every origin in every string. Its cardinality is bounded uniformly in \(F\) by a power of \(1/\delta\) times a constant depending on the fixed parameters. Thus we can sum the single-frequency estimates without interchanging a maximum and an average.

We apply this reduction first to a finite interval, then to a stationary sign process.
\begin{proof}[Proof of Theorem~\ref{fixed}]
If the mean at a given $F$ is at least $2\delta$, there are at least $\delta X$ origins with a sum of modulus at least $\delta$. Group the $X$ origins into consecutive strings of length $H$, padding the last string with unused positions. The total padded length is at most $2X$. Strings with fewer than $\delta H/4$ good origins account for at most $\delta X/2$ good origins. Apply Lemma~\ref{pivot} with $\delta/4$ to every remaining string. There are at least \(\delta X/(2H)\) remaining strings. Hence at least $X/B(\delta)$ original positions satisfy \eqref{freezeb} with enlarged bounds. Summing that inequality, we can extend each translated sum over origins to $[1,2X]$ by positivity. Hence
\begin{equation}\label{transfer}
 1\le B(\delta)\left(Y_\tau^{-1/2}+
  \sup_\gamma\frac1{2X}\sum_{m=1}^{2X}|F_{m,L}^{u}(\gamma)|\right).
\end{equation}

If \(Y_\tau\) was too small for the preceding argument, the first term suffices after increasing the power in \(B\). For \(u=\lambda\) and \(L\ge10\), the second term is
\[
 \ll\frac{\log\log L}{\log L}+\frac1{(\log(2X))^{1/700}}+\frac1X
 \qquad\text{by \cite[Theorem~1.3]{MRT}}.
\]
On \(m<x<m+1\) the integer points of \([x,x+L]\) are precisely \(m+1,\ldots,m+L\), and replacing \(h\) by \(m+h\) changes the sum by a unit factor. This accounts for the conversion of the integral and the two endpoints. Take \(\delta\) to be one third of the mean when it is positive. Since the powers of \(\delta^{-1}\) depend only on \(k,\tau\), \eqref{transfer} implies \eqref{fixedest} after reducing \(\gamma\) if necessary. Bounded \(Y_\tau\) is absorbed into the constant. Positivity gives the dyadic version by extending the range to \([1,2X]\).

For a stationary sign process the same proof applies to a random string of \(H\) origins. A mean at least \(2\delta\) implies an expected number of good positions at least \(\delta H\). With probability at least \(\delta/2\) there are at least \(\delta H/2\) good positions. Sum \eqref{freezeb} over the selected rows on this event, then drop the event on the right and use stationarity. This gives
\[
 1\le B(\delta)\left(Y_\tau^{-1/2}+
        \sup_{\gamma}\E |F^u_{0,L}(\gamma)|\right).
\]
Under every logarithmic limit law of \(\lambda\), Tao's two-point theorem \cite[Theorem~1.2]{Tao} gives \(\E u(i)u(j)=0\) for distinct fixed positive \(i,j\). Take the forms \(n+i,n+j\) and, for moving windows, take \(x=V_l\) and \(\omega=V_l/U_l\). The harmonic mass is \(\log\omega+O(1)\). Consequently
\[
 \E |F^u_{0,L}(\gamma)|^2
   =L^{-2}\sum_{h,h'=1}^L e\big(\gamma(h'-h)\big)\E u(h)u(h')
   =1/L .
\]
Cauchy--Schwarz therefore gives \(1\le B(\delta)(Y_\tau^{-1/2}+L^{-1/2})\ll B(\delta)Y_\tau^{-1/4}\). This proves the claimed power bound uniformly over the laws, by \eqref{fixedlimits} below.

Finally fix $\delta>0$ and let $\omega$ be a common modulus of continuity for the family of $F$. The same character argument applies for all sufficiently large $H$ and small $\Delta$ at this fixed threshold. The Fejér approximation now costs $O_k(|m|\omega(M^{-1/2})+M^{-1/2})$, so $M$ and the denominators at the first level are bounded independently of $F,H$. At the second level and for the slope itself the errors are at most
\[
 C_\delta\big(\Delta+H^{-1}+\omega(C_\delta/H)\big)=o(1).
\]
Here $C_\delta$ can depend on the fixed family parameters. Use this bound in place of $Y_\tau^{-1}$ and take $L$ of order the inverse square root of the bound. Then \(L\to\infty\), \(L/H\to0\), and \eqref{transfer} or its stationary version contradicts a mean at least $2\delta$. This proves the continuous case.
\end{proof}

The argument also treats a finite union of graphs by summing the estimates. The number of graphs may grow if its product with the right side of \eqref{fixedest} still tends to zero. A general compact null set can have arbitrarily large covering numbers. To treat such sets we shall track individual leading coefficients.

\section{Correlations at a prescribed leading coefficient}\label{profiles}

When the lower coefficients are free they absorb every translation of a polynomial. This makes the problem with a fixed leading coefficient subadditive. We first explain how to choose that coefficient on an ergodic component without interchanging an integral and a maximum.

Use the compact system
\[
 Y=\{-1,1\}^{\Z}\times\widehat\Z,\qquad T(x,J)=((x_{i+1})_{i\in\Z},J+1),\qquad f(x,J)=x_0.
\]
Let $\M$ be the set of weak limits of the laws of $((\lambda(n+j))_{j\in\Z},n)$ under $\E_X$ with arbitrary signs at nonpositive arguments. For $y\in Y$ we use $M_{H,k}(y,C)$ with $f(T^h y)$ in place of $\lambda(n+h)$. For fixed $H$ it is continuous, whence
\begin{equation}\label{fixedlimits}
 \A_{H,k}(C)=\max_{\mu\in\M}\int M_{H,k}(y,C)\dd\mu(y).
\end{equation}

Here \(\widehat\Z\) is the inverse limit of the finite residue rings, with integers embedded diagonally. A fixed positive shift \(t\) changes an ordinary average of a bounded sequence by \(O(t/X)\), and a logarithmic one by \(O_t(1)\) before normalisation, by telescoping the weights. This proves invariance. The reductions of \(J\) modulo all integers must be uniform by translation, so \(J\) is Haar under any invariant law. The space of invariant laws is compact for weak convergence, and the set of subsequential limits is closed.

For an invariant law $\xi$, a continuous function $g$ with $|g|\le1$ and a compact $K\subset\T$ write
\[
 \begin{gathered} W_{H,s}(g,K)(y)=
 \max_{\alpha\in K,\,\deg Q<s}\left|
 \frac1H\sum_{h=1}^H g(T^h y)e(-\alpha h^s-Q(h))\right|,\\
 A_s^g(\xi,K)=\inf_H\int W_{H,s}(g,K)\dd\xi .\end{gathered}
\]
Below $c_s^g(\xi,\alpha)=A_s^g(\xi,\{\alpha\})$. We omit $g$ for $f$. All definitions also apply to any compact metrisable system with a homeomorphism. The quantity $H W_{H,s}$ is subadditive along the transformation, since shifting a polynomial preserves its leading coefficient and allows all lower coefficients. Fekete's lemma identifies the infimum with the limit. The functions $c_s^g$ are upper semicontinuous jointly in $\xi,\alpha$, as infima of continuous functions.

\begin{lem}[Localisation]\label{localise}
For ergodic $\xi$ one has $A_s^g(\xi,K)=\max_{\alpha\in K}c_s^g(\xi,\alpha)$. For almost all $y$ under $\xi$ one has, simultaneously for every $\alpha$,
\begin{equation}\label{simult}
 \limsup_{H\to\infty}W_{H,s}(g,\{\alpha\})(y)\le c_s^g(\xi,\alpha).
\end{equation}
Writing $\mu=\int\xi\dd\pi_\mu(\xi)$ for the ergodic decomposition of any invariant law, we have
\begin{equation}\label{maxlaw}
 \lim_H\A_{H,s}(\T^{s-1}\times K)
 =\max_{\mu\in\M} A_s(\mu,K)
 =\max_{\mu\in\M}\int\max_{\alpha\in K}c_s(\xi,\alpha)\dd\pi_\mu(\xi).
\end{equation}
\end{lem}
\begin{proof}

For ergodic \(\xi\), Kingman's subadditive ergodic theorem gives convergence almost surely to \(A_s^g(\xi,K)\) for each fixed \(K\). Impose this simultaneously for all closed arcs with rational endpoints. If such arcs \(I_l\) decrease to \(\{\alpha\}\), then
\[
 \inf_l A_s^g(\xi,I_l)
 =\inf_H\inf_l\int W_{H,s}(g,I_l)\dd\xi=c_s^g(\xi,\alpha).
\]
Here the maxima decrease at each fixed \(H\) by compactness. This proves \eqref{simult} on one full-measure set. At a point where convergence holds also for \(K\ne\varnothing\), take a cluster point of maximising leading coefficients. Use arcs containing that point in their interiors. Along the chosen subsequence the maxima are bounded by those over each such arc eventually. Shrinking the arcs proves the upper bound by the maximum of \(c_s^g\) on \(K\), and inclusion gives the reverse. Bounded convergence now gives the ergodic integral in \eqref{maxlaw}.

For the limit over all arithmetic laws, take a subsequence realising the upper limit in \(H\), choose maximising laws \(\mu_H\) in \eqref{fixedlimits}, and pass to \(\mu_H\to\mu\in\M\). Splitting into \(h\)-blocks, for fixed \(h\le H\), gives
\[
 \int W_{H,s}(f,K)\dd\mu_H
 \le\int W_{h,s}(f,K)\dd\mu_H+h/H
\]
by invariance. Pass to the limit at fixed \(h\), then take the infimum in \(h\). Keeping any one law gives the reverse inequality for the lower limit in \(H\). This proves both existence and attainment in \eqref{maxlaw}.
\end{proof}

\subsection{Finite lists above a threshold}\label{finite}
The large sieve in \cite[Proposition~3.3]{MRTTZ} groups phases up to equivalence on one interval. Here the leading coefficients are fixed as the block length grows. We need to count distinct points of the circle, even when their differences are rational.

\begin{lem}[Number of large leading coefficients]\label{finitelemma}
Let \(\xi\) be ergodic, \(g\) continuous with \(|g|\le1\), and \(0<u\le1\). For \(s\ge2\) and every \(\eps>0\),
\begin{equation}\label{countpower}
 \#\{\alpha\in\T:c_s^g(\xi,\alpha)>u\}
 \ll_{s,\eps}u^{-2s-\eps}.
\end{equation}
For \(s=1\) the bound is \(u^{-2}\).
\end{lem}

\begin{proof}
Choose any \(N\) distinct such coefficients \(\alpha_i\). At a common typical point of the component and all sufficiently large \(H\), choose polynomial vectors \(v_i=(e(P_i(h)))_{h\le H}\) with those leading coefficients and correlations of modulus \(>u\) against \(w=(g(T^h y))_{h\le H}\). Use the probability inner product. The Gram matrix \(G_H=(\langle v_i,v_j\rangle)_{i,j}\) satisfies
\[
 Nu^2\le\sum_i|\langle w,v_i\rangle|^2\le\|G_H\|_{\rm op},
\]
since \(\|w\|_2\le1\). Pass to an entrywise limit \(G\) along a subsequence. In degree one the geometric sum gives \(G=I\). Take \(s\ge2\) from now on.

\emph{One entry.}
If \(\alpha_i-\alpha_j\) is irrational, \(G_{ij}=0\) by Section~\ref{weyl}(a). For a nonzero reduced difference \(a/q\) we claim \(|G_{ij}|\ll_s q^{-1/s}\). If the entry is nonzero, the same inverse estimate gives, after extraction, coefficients
\[
 \beta_l+H^{-l}(v_l'+o(1))\pmod1\qquad(1\le l\le s)
\]
for the difference polynomial, with fixed rational \(\beta_l\) and real \(v_l'\). The leading difference is fixed, so \(\beta_s=a/q\) and \(v_s'=0\). Let \(M\) be the least common denominator and \(F(X)=\sum_{l=1}^s M\beta_l X^l\) using fixed representatives. Splitting into residues modulo \(M\) and taking Riemann sums gives
\[
 |G_{ij}|=
 \left|\frac1M\sum_{x\bmod M} e(F(x)/M)\right|
 \left|\int_0^1 e\left(\sum_{l=1}^s v_l' t^l\right)\dd t\right|
 \ll_s M^{-1/s}\le q^{-1/s}.
\]
Indeed \(q\mid M\), and minimality of \(M\) makes the content of \(F\) coprime to \(M\). We used the uniform complete-sum estimate recorded in \cite[p.~441, (10)]{LV}. It also follows from \cite[Theorem~1.1]{CPR} since there are at most \(s\) nonzero monomials. The uniformity matters because the lower coefficients can enlarge the modulus.

\emph{Compatibility around a closed walk.}
In one row at most \(\sum_{q\le Q}\varphi(q)\ll Q^2\) entries have reduced denominator at most \(Q\). Using this alone would give \(N\ll_s u^{-4s}\). To improve the estimate, let \(A_Q\) be the symmetric zero-one matrix indicating rational differences of denominator at most \(Q\), with ones on the diagonal. For an even integer \(R\ge2\), \(\operatorname{tr}(A_Q^R)\) counts closed walks.

Fix a starting point and the successive denominators \(q_1,\ldots,q_R\le Q\). The increments determine every subsequent vertex since the points are distinct. Allow all numerators and drop the conditions on intermediate vertices. The increments must sum to zero modulo one. Writing \(L=\operatorname{lcm}(q_1,\ldots,q_R)\), the map
\[
 \prod_{j=1}^R\Z/q_j\Z\longrightarrow\T,\qquad
 (a_j)_j\longmapsto\sum_{j=1}^R a_j/q_j
\]
has image of order \(L\). Thus at most \(\prod_j q_j/L\) choices remain. Each \(q_j\) divides \(L\). For any \(\eta>0\), the divisor bound gives
\[
 \|A_Q\|_{\rm op}^R\le\operatorname{tr}(A_Q^R)
 \le NQ^R\sum_{L\le Q^R}\frac{\tau(L)^R}{L}
 \ll_{R,\eta} NQ^{R(1+\eta)}.
\]
Here \(\tau(L)\) counts the positive divisors of \(L\), so \(\tau(L)^R\ll_{R,\eta} L^\eta\) for fixed \(R\).

\emph{Summing the denominator ranges.}
For a unit vector \(x\), bound the quadratic form on \(Q\le q<2Q\) by a constant times \(Q^{-1/s}\langle A_{2Q}|x|,|x|\rangle\), where \(|x|\) is entrywise absolute value. Denominators above \(N\) cost \(O_s(N^{1-1/s})\) by the entry bound and \(\|x\|_1^2\le N\). Summing over dyadic \(Q\le N\) gives
\[
 Nu^2\le \|G\|_{\rm op}
 \ll_{s,R,\eta} N^{1-1/s}+N^{1/R}\sum_{Q\le N}^{\rm dyadic}Q^{1-1/s+\eta}
 \ll_{s,R,\eta} N^{1-1/s+1/R+\eta}.
\]
Choose \(R\) large and \(\eta\) small so that \(1/s-1/R-\eta\ge 2/(2s+\eps)\). The resulting bound is uniform over all finite selections, proving \eqref{countpower}.
\end{proof}

All finite lists below are measurable. For example, on the standard Borel space of ergodic laws the graph $\{(\xi,\alpha):c_s^g(\xi,\alpha)>u\}$ is Borel with uniformly finite sections. Here is a direct enumeration. For a closed arc \(I\) with rational endpoints, the event of at least \(j\) entries in \(I\) is a countable union over \(l\) of the events of \(j\) points of \(I\) separated by \(1/l\) with \(c_s^g\ge u+1/l\). Each latter event is closed in the space of invariant laws before restriction to ergodic laws, by compactness and upper semicontinuity. Counts in \([0,t)\) for rational \(t\le1\) follow by increasing unions of closed subintervals, using representatives in \([0,1)\). These counts locate every entry in increasing order. One can now discard rational entries measurably. In particular
\[
 b_s^g(\xi)=\sup_{\alpha\in\Irr}c_s^g(\xi,\alpha),\qquad
 B_s=\sup_{\mu\in\M}\int b_s(\xi)\dd\pi_\mu(\xi)
\]
are well defined, and a positive supremum on a component is attained and can be selected measurably. We call \(b_s\) the largest irrational response on the component. In the definition of \(B_s\) we keep a supremum, since \(\Irr\) need not contain the limit of a converging sequence of irrational coefficients.

\subsection{Rational leading terms and periodic twists}
For a polynomial $R$ with rational coefficients modulo one, write $g_R(y)=f(y)e(-R(J))$. Only a finite residue of $J$ is used. For $s\ge2$ and $r\in\Rat$ one has exactly
\begin{equation}\label{rationaldrop}
 c_s^{g_R}(\xi,r)= A_{s-1}^{g_{R+r z^s}}(\xi,\T).
\end{equation}
Here \(z\) denotes the formal argument of \(R\). At each $y$, subtracting $r(J+h)^s$ instead of $rh^s$ changes only the free lower coefficients. For every fixed \(\alpha\), \(\int c_1(\xi,\alpha)\dd\pi_\mu(\xi)=0\) for every \(\mu\in\M\). Indeed, bound the integral by \(\A_{H,1}(\{\alpha\})\) and send \(H\) to infinity, using \cite[Theorem~1.3]{MRT} for ordinary averages and the second moment from \cite[Theorem~1.2]{Tao} for logarithmic averages. Intersecting countably many full-measure sets gives simultaneous vanishing at all rational linear frequencies. Expanding a periodic factor in finite Fourier series gives the same assertion for every $g_R$ simultaneously. Thus, for almost every component, a positive value of $A_k(\xi,\T)$ can be written
\begin{equation}\label{rationalrealise}
 A_k(\xi,\T)=c_s^{g_R}(\xi,\alpha),\quad
 1\le s\le k,\quad \alpha\in\Irr,\quad R(z)=\sum_{j=s+1}^k r_jz^j,\quad r_j\in\Rat .
\end{equation}
Choose a maximising coefficient by Lemma~\ref{localise} and descend by \eqref{rationaldrop} whenever it is rational. The countable set of possible pairs $(s,R)$ and measurability above allow measurable choices.

For any rational $R$ of period dividing $q$, finite Fourier expansion and Cauchy--Schwarz give
\begin{equation}\label{twistcomp}
 q^{-1/2}b_s(\xi)\le b_s^{g_R}(\xi)\le \sqrt q\, b_s(\xi).
\end{equation}
The sum of the moduli of the Fourier coefficients is at most \(\sqrt q\), since their squares sum to one. For $s>1$ a linear frequency shift is absorbed in $Q$. For $s=1$ take the finite maximum over rational translates of the original irrational frequency after taking the block limit at a typical point for those finitely many frequencies. Apply the same argument to the inverse twist for the other inequality.

\section{Prime division and positive-volume tests}\label{lowerproof}

We want a lower bound involving the volume of a section of \(C\). First we move an irrational leading coefficient around the circle while retaining its correlation. Then we realise the correlation on an invariant extension where translation distributes all lower coefficients. Keeping these operations separate allows sections with boundary of positive measure.

\subsection{Restriction to multiples of a prime}
For $b\ge1$ put
\[
 R_b^{\rm div}(x,J)=((\lambda(b)x_{bi})_{i\in\Z},J/b)
 \quad\text{on }\{b\mid J\},\qquad
 \xi^{[b]}=(R_b^{\rm div})_*(b\ind_{b\mid J}\xi).
\]
These maps are the division maps in Sawin's model \cite[Definition~1.1]{Sawin}, also used in \cite[\S4.1]{Linear}. The map intertwines $T^b$ and $T$. When $\xi$ is ergodic, the normalised restriction to $b\mid J$ is ergodic for $T^b$ because its $b$ translates partition the space. The image is ergodic. For every arithmetic limit $\mu$ and each fixed $b$,
\begin{equation}\label{divide}
 \mu^{[b]}\in\M,\qquad
 \mu^{[b]}=\mu\quad\text{in the logarithmic case}.
\end{equation}
Indeed, substitute $n=b\ell$ on every cylinder. The ordinary endpoint changes to $\lfloor X/b\rfloor$ with negligible rounding. The logarithmic window changes by $O_b(1)$ in unnormalised harmonic mass. Complete multiplicativity gives the sign identity. Therefore the map $\xi\mapsto\xi^{[b]}$ sends $\pi_\mu$ to $\pi_{\mu^{[b]}}$, by uniqueness of the ergodic decomposition.

For restriction to multiples compare Matomäki, Radziwiłł and Tao \cite[Proposition~2.5]{MRT20} and KLRT \cite[\S4.2]{KLRT}. The polynomial change of scale occurs in MRTTZ \cite[Proposition~3.4]{MRTTZ}. Here the leading coefficient is prescribed and all lower coefficients are free. We can therefore keep one maximising phase for a whole finite set of primes. Exact orthogonality on a common period, as in \cite[\S2.2]{Linear}, then gives a square-sum bound for the positive losses.

\ifdim\dimexpr\pagegoal-\pagetotal\relax<5\baselineskip\newpage\fi
\begin{lem}[One-sided coefficient estimate]\label{bess}
Let $g=g_R$ and let $q$ be a common denominator of $R$. For every invariant $\xi$, every $s\ge1$ and every $\alpha$,
\begin{equation}\label{bessel}
 \sum_{p\equiv1\bmod q}
 \frac{\big(c_s^g(\xi,\alpha)-c_s^g(\xi^{[p]},p^s\alpha)\big)_+^2}{p-1}
 \le 1 ,
\end{equation}
where the sum is over primes and $v_+=\max(v,0)$.
\end{lem}
\begin{proof}
Fix a finite set of the primes and let $H$ run through multiples of their product. At $y$ choose a maximising polynomial $P$ of leading coefficient $\alpha$ and put $v(h)=g(T^h y)e(-P(h))$. In the uniform probability inner product on $1\le h\le H$, the vectors
\[
 u_p(h)=\frac{p\ind_{p\mid J+h}-1}{\sqrt{p-1}}
\]
are orthonormal by the Chinese remainder theorem. Write $a=J\bmod p$ in $[0,p-1]$. The selected indices are $h=pi-a$, $1\le i\le H/p$. The compressed phase has leading coefficient $p^s\alpha$. The identity $R(pz)=R(z)$ on $\widehat\Z$ implies
$g(R_p^{\rm div}T^{pi-a}y)=-g(T^{pi-a}y)$.
Thus
\[
 W_{H,s}(g,\{\alpha\})(y)\le
 W_{H/p,s}(g,\{p^s\alpha\})(R_p^{\rm div}T^{-a}y)
 +\sqrt{p-1}\,|\langle v,u_p\rangle|.
\]
Under $\xi$, $T^{-a}y$ has law $p\ind_{p\mid J}\xi$ by splitting into the $p$ residues. Square the positive parts of the differences divided by $\sqrt{p-1}$, sum and apply Bessel. Integrating and using Jensen gives the same inequality for the differences of the integrals. Pass to the block limits and exhaust the primes.
\end{proof}

We use the notation $\pav$ for weights $1/(pW)$ over primes $p\le P$ in a fixed reduced progression, with $W$ the sum of their reciprocals. The progression will always be specified. As $P\to\infty$, $W\to\infty$. Writing \(l_p\) for the positive loss in \eqref{bessel}, Cauchy--Schwarz gives \(\sum_{p\le P}l_p/p\le (\sum l_p^2/(p-1))^{1/2} W^{1/2}\) in any subprogression of \(1\bmod q\). Thus \(\pav l_p\le W^{-1/2}\). We will also use
\begin{equation}\label{rhineq}
 \pav e\left(\sum_{j=1}^k\gamma_jp^j\right)\longrightarrow0
 \quad\text{if some }\gamma_j\in\Irr .
\end{equation}

Rhin's theorem \cite{Rhin}, in the form given by Bergelson, Kolesnik and Son \cite[Theorem~1.5 and Remark~3.1]{BKS}, gives equidistribution on all primes if at least one nonconstant coefficient is irrational. Expanding a fixed progression indicator into additive characters only adds a rational linear coefficient. For a reduced class modulo \(Q\), the prime number theorem in arithmetic progressions gives a prime count asymptotic to \(\operatorname{Li}(P)/\varphi(Q)\). Partial summation gives \(W\sim(\log\log P)/\varphi(Q)\) and changes an \(o(P/\log P)\) exponential sum into \(o(\log\log P)\). All moduli are fixed at this step.

\subsection{Transporting selected coefficients}\label{transport}
Fix \(\mu\in\M\). Partition a measurable subset of its components into finitely many groups indexed by \((s,R)\) as in \eqref{rationalrealise}, allowing \(R=0\). Choose an irrational \(\alpha(\xi)\) measurably on each group and put \(v=c_s^{g_R}(\xi,\alpha)\). For \(p\equiv1\) modulo a common denominator form the triples
\[
 \left(\xi^{[p]},\ p^s\alpha,\ 
      \min\{v,c_s^{g_R}(\xi^{[p]},p^s\alpha)\}\right)
\]
with component measure restricted to the group. Average by \(\pav\) and take simultaneous weak limits \(\nu_{s,R}\) on the compact space of invariant laws times \(\T\times[0,1]\). In coordinates \((\eta,\theta,w)\),
\begin{align}
 &w\le c_s^{g_R}(\eta,\theta)\quad \nu_{s,R}\text{-almost surely},\label{weakupper}\\
 &(\theta,w)_*\nu_{s,R}=m\otimes v_*(\pi_\mu|_{\text{group}}),\label{weakhaar}\\
 &\sum_{s,R}\int\left(\int M_{H,k}(y,C)\dd\eta\right)\dd\nu_{s,R}
 \le\A_{H,k}(C)\quad\text{for every }H,C. \label{weakdom}
\end{align}
Each \(\nu_{s,R}\) is a subprobability measure with the mass of its source group. At each fixed prime we push forward the disjoint groups of the same decomposition before taking the limit. Their sum is bounded by the pushforward of the entire decomposition, so there is no factor counting groups in \eqref{weakdom}.

In \eqref{weakupper} the hypograph is closed by upper semicontinuity. For \eqref{weakhaar} replace the last coordinate by \(v\) at mean cost at most \(W^{-1/2}\) using \eqref{bessel}, then use \eqref{rhineq} for each fixed irrational $\alpha(\xi)$ and dominated convergence. For \eqref{weakdom} use \eqref{divide} and \eqref{fixedlimits} at each prime, then continuity of the block maximum at fixed \(H\). The limit \(\eta\) need not be ergodic. Membership \(\mu^{[p]}\in\M\) suffices here. Equality of the two laws will matter when we count locations.

\subsection{A stationary realisation of a leading coefficient}\label{realise}
Let $S_s$ act on $\T^{s+1}$ by shifting the polynomial $P_z(h)=\sum_{j=0}^s z_jh^j$ by one. Thus $(S_s^t z)_i=D_iP_z(t)$. For any invariant $\eta$ and fixed $\theta$, there is a $(T\times S_s)$-invariant probability $\rho$ of marginal $\eta$ on $Y$, supported on $z_s=\theta$, with
\begin{equation}\label{join}
 \int U\dd\rho=c_s^{g_R}(\eta,\theta),\qquad U(y,z)=g_R(y)e(-z_0).
\end{equation}
Choose the first maximiser on a finite grid of mesh \(H^{-s-1}\) in the lower coefficients, with error \(O_s(H^{-1})\). Adjust the constant to give a real nonnegative sum. Average this measurable graph over iterates \(1,\ldots,H\) and pass to a weak limit. Telescoping gives invariance and the averaged integral gives \eqref{join}.

If \(\theta\) is irrational, \(z'=(z_1,\ldots,z_{s-1})\) has Haar distribution even conditional on \(J\bmod q\) and on the invariant sigma-field, for every \(q\). Indeed, for a nonzero character of \(z'\) let \(i\) be the smallest coordinate with nonzero multiplier \(m_i\). Its value on the translated vector is an exponential with leading coefficient \(m_i\binom si\theta\) at degree \(s-i\). Weyl's theorem on each progression of shifts still applies since passing to step \(q\) multiplies that coefficient by \(q^{s-i}\). Average against any bounded invariant weight and a prescribed residue of \(J\). This gives zero for every such character. The zero character gives probability \(1/q\) for the residue, by invariance. Equality of measures extends the assertion to Borel sets. The lower vector is empty for \(s=1\).

\subsection{Reading a rational section}\label{besttail}
Fix \(b=(b_{s+1},\ldots,b_k)\in\Rat^{k-s}\), write \(qb=0\) and put \(B_b(h)=\sum_{j>s} b_j h^j\). With brackets denoting a complete period mean, define
\[
 G_s(b)=\sup_{r\in\Rat^s}\big|[e(B_b+P_r)]\big|.
\]
Taking \(r=(\ell/q,0,\ldots,0)\), Parseval on \(\Z/q\Z\) gives
\[
 \sum_{\ell=0}^{q-1}\left|\frac1q\sum_{h=0}^{q-1}e(B_b(h)+\ell h/q)\right|^2=1,
 \qquad q^{-1/2}\le G_s(b)\le1 .
\]
The supremum is attained. If the modulus is at least \(1/(2\sqrt q)\), apply estimate (a) of Section~\ref{weyl} on arbitrarily long multiples of the period. Some denominator bounded by \(C_k q^{C_k}\) recurs and clears every coefficient in the limit. Thus a finite set suffices. In particular \(G_s(b)=1\) exactly when \(b\) extends to a vector in \(\Lambda_k\), since a constant exponential must agree with its value at zero. The empty tail has factor one.

\begin{lem}[From one leading coefficient to a section]\label{reading}
Let \(\eta\) be invariant, \(\theta\in\Irr\), and let \(r\) attain \(G_s(b)\). Then
\begin{equation}\label{readtail}
 \liminf_H\int M_{H,k}(y,C)\dd\eta
 \ \ge\ G_s(b)\,c_s(\eta,\theta)\,
 m_{s-1}\{z':(z',\theta)+r\in C_b\}.
\end{equation}
For \(s=1\), \(m_0\) is unit mass on the singleton \(\T^0\), so the last factor is \(\ind_{C_b}(\theta+r_1)\). When \(s\ge2\) one may instead take an offset \(r=(\ell/q,0,\ldots,0)\) and replace \(G_s(b)\) by \(q^{-1/2}\).
\end{lem}
\begin{proof}
Use \eqref{join} with \(R=0\). Put \(F(z)=\ind_{C_b}((z',\theta)+r)\) and \(w(h)=e(-B_b(h)-P_r(h))\). When \(F=1\), adding \(P_r+B_b\) to \(P_z\) gives an admissible phase up to its constant. Thus
\begin{align*}
 \int M_{H,k}(y,C)\dd\eta
 &\ge\left|\int F(z)\frac1H\sum_{h=1}^H w(h)
        U(T^hy,S_s^h z)\dd\rho\right|\\
 &=\left|\int U(y,z)\left(\frac1H\sum_{h=1}^H w(h)F(S_s^{-h}z)\right)\dd\rho\right|.
\end{align*}
The inner average tends in \(L^1(\rho)\) to \([w]\int F\dd\rho\). For continuous tests of the lower vector this follows by Weyl on each progression of negative shifts and bounded convergence. For the indicator approximate in \(L^1(m_{s-1})\) by continuous functions. Invariance bounds the error after averaging by the same \(L^1\) error for every \(H\). For \(s=1\) the event is constant. Taking limits gives \eqref{readtail}. The last variant follows by choosing a linear correction from the Parseval identity.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{sections}]
Fix \(\mu\) and use a single group with \(R=0\) in Section~\ref{transport}, selecting an irrational maximiser of degree \(s\) wherever \(b_s(\xi)>0\). Write \(V(\theta)=m_{s-1}\{z':(z',\theta)+r\in C_b\}\). The transported \(\theta\) is irrational almost surely by \eqref{weakhaar}. Fatou's lemma in \eqref{weakdom}, then \eqref{readtail}, \eqref{weakupper} and \eqref{weakhaar}, give
\begin{align*}
 \liminf_H\A_{H,k}(C)
 &\ge G_s(b)\int V(\theta)c_s(\eta,\theta)\dd\nu_{s,0}(\eta,\theta,w)\\
 &\ge G_s(b)\int V(\theta)w\dd\nu_{s,0}(\eta,\theta,w)\\
 &=G_s(b)\,m_s(C_b)\int b_s(\xi)\dd\pi_\mu(\xi).
\end{align*}
The last equality uses translation invariance of \(m_s\) and Fubini, including the offset of the leading coefficient. Taking the supremum over \(\mu\) proves the stronger bound
\begin{equation}\label{lowerstrong}
 \liminf_H\A_{H,k}(C)\ge G_s(b)\,m_s(C_b)\,B_s .
\end{equation}
By \eqref{maxlaw} we have \(T_s\le B_s\). Taking the empty tail in degree \(s\) and using the reality of the signs gives
\begin{equation}\label{sandwich}
 m(K_*\cup(-K_*))\, B_s\ \le\ T_s\ \le\ B_s ,
\end{equation}
which proves independence of the vanishing test.
\end{proof}

\begin{proof}[Proof of the comparison in Theorem~\ref{slopetest}]

Put \(E=D\cup(-D)\) and \(d=m(E)\). A direct application of \eqref{lowerstrong} to one section could lose a factor depending on its denominator. To keep the full size of the maximum, retain the rational polynomial as a twist of the observable.

Take a law attaining \(\LL_k\) in \eqref{maxlaw}. Use \eqref{rationalrealise} and keep finitely many groups losing at most \(\eps\) in total integral. Transport the choices by \eqref{weakupper}--\eqref{weakdom}. For each resulting triple with irrational \(\theta\) apply \eqref{join} to its \(g_R\). The coefficient of \(h\) in \(P_z(h)+R(J+h)\) is \(z_1+R'(J)\). On the event \(A=\{z_1+R'(J)\in E\}\) the modulus of the \(H\)-term average of \(U\circ(T\times S_s)^h\) is bounded by the maximum in \eqref{slopelb} by reality.

Conditional on the invariant sigma-field \(\mathcal I\) of the extension this event has probability
\[
 d_R(\theta)=
 \begin{cases}
 d,&s\ge2,\\
 q^{-1}\sum_{a=0}^{q-1}\ind_E(\theta+R'(a)),&s=1 ,
 \end{cases}
\]
where \(q\) clears the denominators of \(R\). This follows from the Haar calculation after \eqref{join}. The ergodic theorem now gives
\[
 \liminf_H\int M_{H,k}(y,D\times\T^{k-1})\dd\eta
 \ge\int\ind_A|\E_\rho(U\mid\mathcal I)|\dd\rho
 \ge d_R(\theta)c_s^{g_R}(\eta,\theta).
\]
This holds for each triple, so a measurable choice of extensions is unnecessary. Use Fatou in \eqref{weakdom} and then \eqref{weakupper}--\eqref{weakhaar}. Since \(\int d_R\dd m=d\) in both cases, the lower bound is \(d(\LL_k-\eps)\). Send \(\eps\) to zero. Apply the symmetry in Section~\ref{aliases} to obtain \(d_k(D)\). Inclusion gives the upper bound.
\end{proof}

\subsection{Mean counts suffice for the logarithmic criterion}\label{oneintensity}
The converse in Theorem~\ref{sections} needs only one degree and a single list. Throughout this subsection \(\mu\) is a logarithmic limit law and \(\xi\) has distribution \(\pi_\mu\).

\begin{lem}[Mean counts on the circle]\label{intensity}
Fix \(u>0\) and \(s\ge1\). For \(I(\xi)=\{\alpha\in\Irr:c_s(\xi,\alpha)>u\}\) and every Borel \(D\subset\T\),
\[
 \E_\xi \#(I(\xi)\cap D)=m(D)\E_\xi |I(\xi)|.
\]
Consequently for any fixed Borel null set \(Z\subset\Irr\),
\begin{equation}\label{nullirr}
 c_s(\xi,\alpha)=0\quad\text{for all }\alpha\in Z
 \quad\text{on almost every component}.
\end{equation}
\end{lem}
\begin{proof}
Choose a prime independently with weights \(1/(pW)\) for \(p\le P\), now over all primes. Map \(\alpha\in I(\xi)\) to \(p^s\alpha\). For this fixed entry of amplitude \(a>u\), inequality~\eqref{bessel} bounds the probability that its image has amplitude at most \(u\) by
\[
 \min\big(1,\,1/(W(a-u)^2)\big).
\]
Indeed, failure costs a positive loss at least \(a-u\), and \(1/p\le1/(p-1)\). Two distinct entries can collide only if their difference has order dividing \(p^s\), hence for at most one prime. The lists are uniformly finite by Lemma~\ref{finitelemma}. First at fixed \(\xi\), then by bounded convergence, the map is an injection into \(I(\xi^{[p]})\) with probability \(1-o(1)\).

By \eqref{divide} the two list lengths have equal expectations. Their difference is bounded, and on successful injections the target length is at least the source length. The expected excess on that event is therefore \(o(1)\). Since the lengths are integers, the map is bijective with probability \(1-o(1)\). For continuous \(\phi\), invariance in law and \eqref{rhineq} now give
\[
 \E_\xi\sum_{\alpha\in I(\xi)}\phi(\alpha)
 =\lim_{P\to\infty}\E_\xi\sum_{\alpha\in I(\xi)}\pav\phi(p^s\alpha)
 =\E_\xi |I(\xi)|\int\phi\dd m .
\]
This determines the mean measure. Apply it to \(Z\) at thresholds \(1/n\) and take a countable union. The exceptional set of components may depend on \(Z\).
\end{proof}

For a compact \(D\subset\Irr\), \(s\ge2\) and \(d=m(D\cup(-D))\), this gives
\begin{equation}\label{powerbd}
 d B_s\ \le\ \lim_H\A_{H,s}(\T^{s-1}\times D)
 \ \ll_{s,\eps}\ d^{\,1/(2s)-\eps}
 \qquad(0<\eps<1/(2s)).
\end{equation}
Indeed, use \eqref{lowerstrong} and reality for the lower bound. For the upper bound, the probability of a hit in \(D\) above \(u\) is at most \(\min(1,C_{s,\eta}d\,u^{-2s-\eta})\) by Lemmas~\ref{finitelemma} and~\ref{intensity}. Its integral for \(0<u<1\) is \(O_{s,\eta}(d^{1/(2s+\eta)})\), by splitting at \(d^{1/(2s+\eta)}\) when \(d>0\). For \(d=0\) use \eqref{nullirr}. Apply \eqref{maxlaw} and choose \(\eta>0\) small enough.

\section{The joint law of large leading coefficients}\label{joint}

Mean counts in arcs do not determine which large coefficients occur together. We ask how the positions can vary once the amplitudes and all rational relations are known.

Frantzikinakis and Host \cite[Theorem~1.6]{FH} describe the logarithmic sign system of \(\lambda\) as a factor of a system without irrational spectrum. A component frequency can still vary with the component. For example, on \(\T^2\) with Haar measure and transformation \((x,y)\mapsto(x,y+x)\), the observable \(e(y)\) has spectral measure \(\delta_x\) at each fixed \(x\), hence mean spectrum \(m\). We keep the entire list of large locations on each component.

Fix a logarithmic law \(\mu\), draw \(\xi\) from \(\pi_\mu\) and for \(r\bmod q\) put
\[
 C_{q,r}=\{J\equiv r\bmod q\},\qquad \xi_{q,r}=q\ind_{C_{q,r}}\xi.
\]
For $\xi$ ergodic under $T$ this is ergodic under $T^q$. Write $c_{s,q,r}(\xi,\alpha)$ for the value of $c_s$ with this law, time $T^q$ and observable $f$. Fix finitely many labels \((s_i,q_i,r_i)\) and write \(c_i=c_{s_i,q_i,r_i}\). For each label list the pairs \((\alpha,c_i(\xi,\alpha))\) with \(c_i>u\), for a common fixed \(u>0\). Use independent uniform orders within the lists to avoid the bias of sorting positions in \([0,1)\).

In a fixed order of labels concatenate the positions in degree \(s\) into \(x_s\in\T^{n_s}\). Record its lattice of rational relations and their values,
\[
 L_s(x_s)=\{h\in\Z^{n_s}:h\cdot x_s\in\Rat\},\qquad
 \rho_s(h)=h\cdot x_s\quad(h\in L_s(x_s)).
\]

\begin{thm}[Conditional joint distribution]\label{marked}
Condition on all list lengths, all amplitudes in their random order and all pairs \((L_s,\rho_s)\), including the values of the relations. The vectors of locations in different degrees are conditionally independent. In each degree the conditional distribution is Haar probability on the affine subtorus
\begin{equation}\label{coset}
 \{z\in\T^{n_s}:h\cdot z=\rho_s(h)\text{ for every }h\in L_s\}.
\end{equation}
In particular the mean counting measure on the irrational locations of any one label is a constant multiple of \(m\). On the event of a positive irrational maximum, a location chosen uniformly among its irrational maximisers has Haar distribution, also after normalised weighting by that maximum.
\end{thm}

For two coordinates in one degree, absence of a nonzero rational relation involving only those coordinates gives product Haar measure on the two-torus. If their relations are generated by \(x_2-3x_1=1/2\), the pair has the law of \((U,3U+1/2)\) for uniform \(U\). Knowing just the lattice would omit the intercept. Across different degrees the same equality has conditional probability zero if either coordinate is irrational. The amplitudes themselves may be dependent.

For the degree-one interpretation, let \(\sigma\) be the spectral measure of \(f\) for the ergodic system \((\xi_{q,r},T^q)\), with \(\int e(h\alpha)\dd\sigma(\alpha)=\int f(T^{qh}y)f(y)\dd\xi_{q,r}(y)\). Then
\begin{equation}\label{spec}
 c_{1,q,r}(\xi,\alpha)^2=\sigma(\{\alpha\}).
\end{equation}
The mean ergodic theorem for the operator \(g\mapsto e(-\alpha)g\circ T^q\) gives the projection onto the corresponding eigenspace. The spectral theorem gives its squared norm, and its modulus is constant almost surely by ergodicity. Taking the mean modulus gives \eqref{spec}. Thus an amplitude threshold \(u\) here corresponds to the mass threshold \(u^2\) in \cite[Theorem~4.1, (14)--(15)]{Linear}. Those identities give the conditional mean count given the atom masses and the mean atomic mass. Here we retain the joint law of the positions.

\begin{proof}[Proof of Theorem~\ref{marked}]
\emph{Division on a residue class.}
Take primes \(p\equiv1\pmod Q\), where \(Q\) is a common multiple of the \(q_i\). For any label \((s,q,r)\), set \(a\equiv q^{-1}J\bmod p\) with \(0\le a<p\). On \(C_{q,r}\) the condition \(p\mid J+qh\) selects \(h=pi-a\) as in Lemma~\ref{bess}. The centred divisibility vectors are orthonormal in \(h\) by the Chinese remainder theorem, since \(p\nmid q\). The shift \(T^{-qa}\) sends \(\xi_{q,r}\) to its normalised restriction to \(p\mid J\). Indeed the \(p\) possible residues of \(a\) have equal probability and each restriction translates to the same law. After division the origin has law \((\xi^{[p]})_{q,r}\), since \(p\equiv1\bmod q\). For arbitrary \(p\) coprime to \(q\) the new residue would be \(p^{-1}r\). Thus the proof of \eqref{bessel} gives
\[
 \sum_{p\equiv1\bmod Q}
 \frac{(c_i(\xi,\alpha)-c_i(\xi^{[p]},p^{s_i}\alpha))_+^2}{p-1}
 \le1 .
\]

\emph{From injections to matching lists.}
Choose the prime independently with reciprocal weights in the indicated progression. Apply the matching argument of Lemma~\ref{intensity} to every label, now keeping rational entries too. The collision argument is unchanged. For each fixed entry of amplitude \(a>u\), the class estimate above bounds the probability of missing the threshold by \(\min(1,1/(W(a-u)^2))\). There is no uniform gap assumption. Bounded convergence and a finite union give simultaneous injections with probability \(1-o(1)\).

Write \(N,N'\) for the total source and target lengths, \(A,A'\) for the total amplitudes. Both pairs have equal expectations by \eqref{divide}. All four quantities are bounded in terms of the labels and \(u\). As in Lemma~\ref{intensity}, equality of the expected lengths makes all injections bijective with probability \(1-o(1)\). Let \(\mathcal E\) denote this last event and write \(a,a'\) for matched amplitudes. Then
\[
 \E\left[\ind_{\mathcal E}\sum|a-a'|\right]
 =\E[\ind_{\mathcal E}(A'-A)]+2\E\left[\ind_{\mathcal E}\sum(a-a')_+\right]=o(1).
\]
The first term follows by equal expectations. The second follows from the class estimate, since the expected positive loss for each source entry at fixed \(\xi\) is at most \(W^{-1/2}\) and the lengths are uniformly bounded. Transport the random order along the bijection and use fresh independent uniform orders on failures. The target order is uniform within each label conditionally on the unordered target lists. Thus in continuous tests on the compact spaces of positions and amplitudes in \([u,1]\) for each possible list dimension we can use the original amplitudes and the locations \(p^s x_s\) in place of the target, at cost \(o(1)\).

\emph{Conditioning on the rational values.}
Now use $p\equiv1\bmod Q\,l!$, where $Q$ is a common multiple of the $q_i$. First send $P\to\infty$ at fixed $l$ and then $l\to\infty$. Against a joint character indexed by $(h_s)_s$, the transformed locations contribute
\[
 \pav e\left(\sum_s p^s h_s\cdot x_s\right).
\]
If one $h_s\cdot x_s$ is irrational the limit is zero by \eqref{rhineq}. Otherwise all these rational numbers are fixed modulo one for large enough $l$, and the result is $e(\sum_s\rho_s(h_s))$. For each fixed $l$ the inner limit in the rational case also exists by the prime number theorem in progressions. Apply bounded convergence, allowing a continuous weight on the amplitudes and an indicator of the list dimensions.

Let \(\mathcal D\) comprise the lengths, amplitudes and all \((L_s,\rho_s)\). Given a list, keep its lengths and amplitudes and resample its positions independently in each degree from \eqref{coset}. This defines a measurable kernel \(K_{\mathcal D}\) since each relation lattice is finitely generated and its values are rational, giving only countably many possibilities in each dimension.

To see that resampling preserves \(\mathcal D\), each \(L_s\) is saturated, since a nonzero integer multiple of an irrational is irrational. Extend a basis of \(L_s\) to an integral basis of \(\Z^{n_s}\). In these coordinates the specified values are fixed and the other coordinates have Haar law. Every \(h\notin L_s\) takes a Haar-distributed value under the resulting character, so by countability there are almost surely no extra rational relations. In particular \eqref{coset} is connected and its Fourier coefficients give exactly the limits just computed.

Characters, weighted by continuous functions of the amplitudes on each dimension, determine the full law. Hence resampling preserves that law. For every bounded measurable test \(\Phi\) of the list and bounded measurable \(g\) of the data, preservation of the data now gives
\[
 \E[g(\mathcal D)\Phi]=\E[g(\mathcal D)K_{\mathcal D}\Phi].
\]
This proves the conditional assertion without having to approximate an indicator of a rational relation by continuous tests. Each irrational coordinate has Haar marginal under the kernel. Sum over coordinates for the counting assertion. At a positive threshold a uniformly chosen largest irrational entry depends for its selection only on the data and auxiliary randomness. Let the threshold decrease to zero to obtain the last assertion.
\end{proof}

\section{From overlapping blocks to rational sections}\label{upperproof}

The remaining direction asks what a large maximum on an arbitrary \(C\) forces. There is a difficulty with conditioning on \emph{one} good block. Its initial coefficient vector belongs to \(C\), but after translation it may spend almost no time there. We will select blocks that return often to finitely many rational translates of \(C\). We must then connect these returns with the correlation, which could in principle come from other times.

\subsection{The coefficient distribution of a single block}
For example, consider \(P_H(h)=\alpha h+\beta_H h^2\) with \(\beta_H\to0\). The slopes at shifts \(t\le H\) are \(\alpha+2\beta_Ht\). If \(\beta_H=1/(2H)\), they become uniform on the circle. If \(\beta_H=H^{-2}\), they converge uniformly to \(\alpha\). The initial coefficient vectors have the same limit, yet the translated slopes have different limiting laws.

For a polynomial $P$ of degree at most $k$, use the vector $z$ of all its coefficients, including the constant. Write $\tau(z)=(z_1,\ldots,z_k)$. In the following lemma, both $P$ and the point of the sign system can vary with $H$. 

\begin{lem}[Distributions of translated coefficients]\label{drift}
Let $\rho$ be any weak limit as $H\to\infty$ of
\[
 \frac1H\sum_{t=1}^H\delta_{(T^t y_H,S_k^t z_H)}
 \quad\text{on }Y\times\T^{k+1}.
\]
It is invariant. For every \(1\le i\le k\) the marginal of $z_i$ is either absolutely continuous with respect to $m$ or supported on a finite subset of a single coset of $\Rat$. Consequently there is one index $s$ for this entire law, with $0\le s\le k$, such that the coordinates above $s$ are rational almost surely and, if $s>0$, $z_s$ is irrational almost surely. When $s>0$, $(z_1,\ldots,z_{s-1})$ has Haar law conditionally on $(z_s,\ldots,z_k)$.
\end{lem}
\begin{proof}
Invariance follows by telescoping. Fix $i$ and suppose the marginal is not Haar. Some nonzero Fourier coefficient, indexed by $l$, is nonzero. The inverse Weyl estimate in Section~\ref{overlap} applied to $lD_iP_{z_H}(t)$ shows, after taking a subsequence, that
\[
 (z_H)_i\to\beta,\qquad
 (z_H)_j=r_j+H^{-(j-i)}(u_j+o(1))\pmod1\quad(j>i)
\]
for fixed rational $r_j$ and real $u_j$. Indeed the denominators are bounded, the binomial factors and $l$ are fixed, and the scaled remainders are bounded. For $i=k$ only the first convergence is needed. Split $t$ into its classes modulo a common denominator of the $r_j$. In each class $D_iP_{z_H}(t)$ has limiting distribution that of
\[
 \beta+r+\sum_{j>i}\binom ji u_j x^{j-i}\pmod1,\qquad x\text{ uniform on }[0,1],
\]
where $r$ is rational and depends on the class. If the polynomial in $x$ is nonconstant, its derivative has only finitely many zeros and the distribution is absolutely continuous. Otherwise there are only finitely many rational shifts of $\beta$. This proves the alternatives, including the possibility of a Haar marginal.

In particular each coordinate is either rational almost surely or irrational almost surely. Take the largest irrational index, or zero when none exists. For a point of the indicated type the top vector $(z_s,\ldots,z_k)$ has finite orbit under translation, since coordinates above $s$ are rational. On each arithmetic progression fixing that vector, the lower vector is uniformly distributed by Weyl. For a nontrivial character take its smallest active index $i<s$. Its phase has irrational coefficient at degree $s-i$ and rational coefficients above it. Averaging this statement by invariance against continuous functions of the top vector proves the conditional assertion.
\end{proof}

\begin{lem}[A positive restricted maximum forces returns]\label{returnlemma}
Suppose $\limsup_H\A_{H,k}(C)>0$. For some $\mu\in\M$ there is a probability law $\Gamma$ on invariant measures $\rho$ as in Lemma~\ref{drift} obtained with \(\tau(z_H)\in C\), a constant $a>0$ and a finite $F\subset\Rat^k$ such that
\begin{align}
 &\Rea\int f(y)e(-z_0)\dd\rho(y,z)\ge a,\qquad
 \rho\{\tau(z)\in C+F\}\ge a\quad\text{for }\Gamma\text{-almost every }\rho,\label{goodrho}\\
 &\int(\op{pr}_Y)_*\rho\dd\Gamma(\rho)\le a^{-1}\mu .\label{domrho}
\end{align}
\end{lem}
\begin{proof}
Pass to a sequence of $H$ and maximising laws $\mu_H\to\mu$ as in \eqref{fixedlimits} with mean maximum at least $3\delta>0$. Choose a maximising polynomial at each origin, adjusting the constant to give a real nonnegative sum. For fixed $H$ this choice depends only on finitely many signs. Call an origin good when the maximum is at least $\delta$. Stationarity gives expected count at least $2\delta H$ among $H$ consecutive origins. The probability of at least $\delta H$ good origins is at least $\delta$. By Lemma~\ref{pivot}, in these strings at least $cH$ origins have at least $cH$ forward shifts as in \eqref{closeness}, for some $c=c(k,\delta)>0$.

Let \(E_H\) be the event at a single origin that it is good and has at least \(cH\) such shifts in \([1,H]\), with no restriction on the containing string. Stationarity gives
\[
 H\mu_H(E_H)=\int\sum_{n=1}^H\ind_{E_H}(T^n y)\dd\mu_H(y)\ \ge\ cH\delta .
\]
Condition \(\mu_H\) on \(E_H\). For each resulting $y$ and its selected coefficients $z_H(y)$ form the empirical measure of Lemma~\ref{drift}. Take a weak limit $\Gamma$ of the distributions of these measures. For each \(\rho\) in the support of \(\Gamma\), every open ball about \(\rho\) has positive limiting lower probability. Taking radii tending to zero gives a sequence of the selected empirical measures converging to \(\rho\), with \(\tau(z_H)\in C\) throughout. The correlation is at least $\delta$ in the limit. At the $cH$ shifts the nonconstant vector lies within $O_{k,\delta}(1/H)$ of $C+F$, where $F$ consists of vectors with common denominator at most the fixed bound in \eqref{closeness}. Closed neighbourhoods followed by continuity from above give the return bound. 
To check domination let \(v\ge0\) be continuous on \(Y\). The average projected law after conditioning integrates \(v\) to
\[
 \frac{1}{\mu_H(E_H)}\int_{E_H}\frac1H\sum_{t=1}^H v(T^t y)\dd\mu_H(y)
 \ \le\ \frac{1}{c\delta}\int v\dd\mu_H .
\]
The inequality uses stationarity before conditioning. Pass to the limit with \(v\) fixed and decrease \(a\) to obtain \eqref{domrho}.
\end{proof}

\subsection{An exact test including ordinary averages}\label{ordinarytest}
For a rational tail $b=(b_{s+1},\ldots,b_k)$ define
\[
 Z_{s,b}=\{\theta\in\Irr:m_{s-1}\{w:(w,\theta,b)\in C\}>0\}.
\]
As before, $m_0$ is unit mass on the singleton. These sets are Borel by integration, and for $s\notin\J(C)$ they are null by Fubini. For $s=1$, let $q$ clear $b$, put $B_b(z)=\sum_{j>1} b_jz^j$ and write
\[
 g_{b,i}(y)=f(y)e(-B_b(J-i)) \qquad(0\le i<q).
\]
For an empty tail take $q=1$ and $B_b=0$.

The residue \(i\) matters because translation can change the only available slope. For instance, with \(B_b(h)=h^2/3\), shifting by \(t\) adds \(2t/3\) to the slope. A section consisting of one irrational point need not contain its translate by \(2/3\). The choice \(i=J\bmod q\) at the initial origin cancels this extra shift in the twisted observable.

\begin{thm}[Vanishing and individual sections]\label{fullcriterion}
For each of the three averages, $\liminf_H\A_{H,k}(C)=0$ if and only if $\limsup_H\A_{H,k}(C)=0$. These conditions are equivalent to the following tests taken together.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $T_s=0$ for every $s\in\J(C)$.
\item For every $s\notin\J(C)$, $s\ge2$ and every rational tail $b$, on almost every component of every $\mu\in\M$ one has $c_s(\xi,\theta)=0$ for all $\theta\in Z_{s,b}$.
\item If $1\notin\J(C)$, for every rational tail $b$ and each $i\bmod q$, on almost every component of every $\mu\in\M$ one has $c_1^{g_{b,i}}(\xi,\theta)=0$ for all $\theta\in Z_{1,b}$.
\end{enumerate}
\end{thm}
The null exceptional sets of components may depend on the law. Each test is measurable by the enumeration in Section~\ref{finite}. Only the tests on the null sets in (ii) and (iii) go beyond the volume criterion.

\begin{proof}

\emph{Necessity.}
Suppose that the lower limit vanishes. Part (i) follows from \eqref{slicelb}. For (ii), suppose a component has a positive response at some \(\theta\in Z_{s,b}\). In Lemma~\ref{reading} take \(\eta=\xi\) and use only a \emph{linear} offset \(\ell/q\). Since \(s\ge2\) this does not change \(\theta\), and the measure in the lower coordinates is preserved. Thus the component integral of \(M_{H,k}\) has strictly positive lower limit.

For (iii) suppose \(c_1^{g_{b,i}}(\xi,\theta)>0\) for some \(\theta\in Z_{1,b}\). On \(J\equiv i\bmod q\), the identity \(B_b(J+h-i)=B_b(h)\) makes that linear correlation with \(g_{b,i}\) admissible for \(f\) on \(C\). At the fixed frequency chosen on the component the absolute average converges almost surely to \(c_1^{g_{b,i}}(\xi,\theta)\) by the subadditive ergodic theorem. The residue has probability \(1/q\). This again gives a strictly positive lower limit of the component integral. In either case a positive-measure set of such components contradicts \eqref{fixedlimits} by Fatou's lemma. The argument on each component only needs convergence at one frequency chosen for that component.

\emph{Sufficiency.}
Conversely, assume (i)--(iii) and suppose Lemma~\ref{returnlemma} applies. At points $y$ generic for their ergodic component $\xi$ of $\mu$, use the simultaneous upper bounds \eqref{simult} in every degree, for $f$ and all the countably many twists above. Include also vanishing at all rational linear frequencies. By \eqref{domrho} these full-measure conditions and (ii)--(iii) hold for $\rho$-almost every $(y,z)$ for $\Gamma$-almost every $\rho$. For $s\in\J(C)$, \eqref{sandwich} gives $b_s(\xi)=0$ almost surely. For measurability, the empirical law of \(y\) recovers its component by Birkhoff applied to a countable dense family of continuous functions. The simultaneous bounds use only the countable arc family from Lemma~\ref{localise}.

Fix one such $\rho$ and let $s$ be its index from Lemma~\ref{drift}. If $s>0$ and $s\notin\J(C)$, put
\[
 Z_s^+=\bigcup_{b\in\Rat^{k-s}}(Z_{s,b}+\Rat).
\]
The return bound in \eqref{goodrho} and Lemma~\ref{drift} give
\[
 0<a\le \int m_{s-1}\{w:(w,z_s,\ldots,z_k)\in C+F\}\dd\rho .
\]
Whenever the integrand is positive, at least one of the finitely many rational translates of \(C\) has a positive lower section there. Subtracting that translation gives a rational tail and changes \(z_s\) by a rational. Hence \(\rho\{z_s\in Z_s^+\}>0\). As \(Z_s^+\) is null, the marginal cannot be absolutely continuous. By the finite-coset alternative the \emph{entire} marginal is concentrated on \(Z_s^+\).

This last step is the reason for taking a distribution of empirical measures in Lemma~\ref{returnlemma}. In one such measure, a positive probability of meeting the null set \(Z_s^+\) forces the probability to be one, since \(Z_s^+\) is invariant under rational translations. A mixture of different cosets could give a probability strictly between zero and one.

If $s=0$, all nonconstant coefficients are rational and their exponential has a finite Fourier expansion in rational linear phases. If $s\in\J(C)$, expand the rational tail in the same way. In degree one this shifts the irrational frequency by rationals, and in higher degrees it changes only lower coefficients. In both cases the stated upper bounds give
\begin{equation}\label{lastavg}
 \frac1L\sum_{h=1}^L f(T^h y)e(-P_z(h))\longrightarrow0 \quad (L\to\infty)
 \qquad \rho\text{-almost surely}.
\end{equation}
For $s\ge2$ outside $\J(C)$ use $z_s=\theta+r$ with $\theta\in Z_{s,b}$ for some $b$ and $r\in\Rat$. Include $rh^s$ in the periodic tail before expanding. All new linear terms have degree less than $s$, so (ii) gives \eqref{lastavg}.

It remains to consider $s=1$ outside $\J(C)$. Here a rational shift of the slope cannot simply be absorbed. Take an empirical sequence for this $\rho$ as in Lemma~\ref{returnlemma}, retaining the initial vectors $\tau(z_H)\in C$ and origins $J_H$. The marginal of \(z_1\) is singular. In the proof of Lemma~\ref{drift} with index one, the real polynomial in the scaling variable is therefore constant. The terms \(j u_j x^{j-1}\), \(j>1\), have distinct positive degrees, so every \(u_j\) vanishes. Consequently, along a subsequence,
\[
 (z_H)_1\to\theta,\qquad
 (z_H)_j=b_j+o(H^{1-j})\pmod1\quad(j>1),\qquad b_j\in\Rat .
\]
Thus $(\theta,b)\in C$ and $\theta$ is irrational, since the limiting slopes are irrational and differ from $\theta$ by rationals. Fix $J_H\equiv i\bmod q$ along a further subsequence. Uniformly for $1\le t\le H$, the translated coefficients of positive degree differ by $o(1)$ from those of $\theta h+B_b(t+h)$, since each order-$j$ error costs at most $O_k(H^{j-1})$. At the translated point the origin is $J_H+t$. Evaluation at each fixed \(h\) is continuous and the residue of the origin is locally constant. Passing to the limit for countably many \(h\) gives, $\rho$-almost surely,
\[
 P_z(h)-z_0=\theta h+B_b(J-i+h)-B_b(J-i)\pmod1
 \qquad(h\in\Z).
\]
The limit defining \(\rho\) was taken separately for each fixed integer \(h\). Only now do we let the length \(L\) of the average in \eqref{lastavg} grow under the limiting law. Since \(\theta\in Z_{1,b}\), (iii) and \eqref{simult} for \(g_{b,i}\) prove \eqref{lastavg} in this last case too. For each \(L\), invariance gives
\[
 \int f(y)e(-z_0)\dd\rho=\int\frac1L\sum_{h=1}^L f(T^h y)e(-P_z(h))\dd\rho .
\]
By bounded convergence the right side tends to zero, contradicting \eqref{goodrho}.
\end{proof}

\begin{proof}[Upper direction in Theorem~\ref{sections}]
In logarithmic averages condition (ii) follows from \eqref{nullirr}. For (iii) expand the twist into rational linear phases and apply \eqref{nullirr} to $Z_{1,b}+\Rat$. This proves \eqref{class}. The null-set claim in Theorem~\ref{slopetest} follows since $\J(D\times\T^{k-1})$ is empty when $m(D)=0$.
\end{proof}

\subsection{Passing to varying lengths}\label{movingproof}
The key to Theorem~\ref{vary} is to obtain both inequalities in \eqref{goodrho} directly from finite averages. This lets the block length grow while the endpoint varies.

\paragraph{Origins near the beginning.}
We first record that
\begin{equation}\label{early}
 \sup_{0\le n\le 2H} M_{H,k}(n,\T^k)=o(1).
\end{equation}
For \(Y\) a power of two, put \(L=\lfloor\sqrt Y\rfloor\). For any interval \(I\) of integers in \((Y,2Y]\) and any real polynomial \(P\) of degree at most \(k\),
\[
 \left|\sum_{j\in I}\lambda(j)e(P(j))\right|
 \le 2L+\sum_{Y\le m<2Y} M_{L,k}(m,\T^k).
\]
Indeed partition into blocks \((m,m+L]\) for one residue class of \(m\bmod L\), discarding at most two incomplete pieces. Each complete block costs at most \(L M_{L,k}(m,\T^k)\) since all coefficients are free. Average over the \(L\) offsets. The right side is \(o(Y)\) by \cite[Corollary~1.1]{MRTTZ} with \(\theta=1/2\). For \(m<x<m+1\) the interval of length \(\sqrt Y\) starting at \(x\) differs from the integer block by at most one term. After normalisation the rounding costs \(O(Y/L)\) in the sum of maxima. Summing the dyadic bounds up to \(3H\), with at most the single integer 1 left over, proves \eqref{early}. The estimates are uniform in the subinterval and in \(P\), so they apply to \(P(j)=P_a(j-n)\).

\begin{proof}[Proof of Theorem~\ref{vary}]
The reverse implication follows by inclusion. For the forward one, assume the iterated upper limit vanishes. Thus (i)--(iii) of Theorem~\ref{fullcriterion} hold. Suppose, to the contrary, that we have averages
\[
  \E_X M_{H,k}(n,C')\ge3\delta,\qquad
  C'\subset C^{[\epsilon]}\ \text{compact},\qquad H\to\infty,\quad\epsilon\to0,
\]
with fixed \(0<\delta<1/3\), suppressing sequence indices. By \eqref{early}, endpoints or window indices tend to infinity after passage to a subsequence. Call an origin good if its maximum is at least \(\delta\). Good origins have probability at least \(2\delta\).

We select good origins of probability bounded below by a positive constant depending only on \(k,\delta\). Each selected origin \(n\) will have at least \(cH\) forward shifts satisfying \eqref{closeness} for the polynomials chosen at \(n\) and \(n+t\). Write \(y_n=((\lambda(n+j))_{j\in\Z},n)\), with the fixed extension convention, and let \(z_n\) denote the chosen coefficients, including the aligning constant. The projected empirical law of a selected block is \(H^{-1}\sum_{t=1}^H\delta_{y_{n+t}}\).

\emph{Ordinary averages.}
By \eqref{early} we can take \(X\ge H\) for both averages. Group the \(X\) origins into strings of \(H\) consecutive integers, padding the last with unused positions. The padded length is at most \(2X\). Strings with fewer than \(\delta H/2\) good origins contain at most \(\delta X\) good origins in total. Apply Lemma~\ref{pivot} to the remaining strings. This gives at least \(c'X\) selected origins with the required shifts. Sample uniformly among them.

Each translated index \(n+t\) occurs at most \(H\) times. Thus the mean projected law is dominated by
\[
  \frac1{c'X}\sum_{m\le 2X}\delta_{y_m}
  \quad\text{or}\quad
  \frac1{c'X}\sum_{X\le m<4X}\delta_{y_m},
\]
respectively. The first is a constant times an ordinary law at endpoint \(2X\). The second is a constant times the convex combination of the dyadic laws at \(X,2X\) with weights \(1/3,2/3\).

\emph{Logarithmic averages.}
Write \(V\) for the upper endpoint and \(W_0\) for the harmonic mass of the window, allowing the initial segment \([1,V]\). We have \(W_0\to\infty\). By \eqref{early} no good origin is below \(H\) for large \(H\). Partition the remaining range into strings of length \(H\). A last incomplete string has harmonic mass at most one. In each complete string the weights vary by a factor at most two. The strings with fewer than \(\delta H/4\) good origins contribute at most \(\delta W_0/2\) in good mass. In every other complete string Lemma~\ref{pivot} selects a fixed positive fraction of its mass. Hence at least \(c'W_0\) in selected mass remains.

Sample the selected origins with weights proportional to \(1/n\). Since \(n\ge H\) and \(1\le t\le H\), we have \(1/n\le2/(n+t)\). Each translated index again occurs at most \(H\) times. The mean projected law is dominated by \(2/(c'W_0)\) times the unnormalised harmonic sum of point masses \(\delta_{y_m}\) over the original window extended up to \(2V\). The added mass is \(O(1)\), which disappears after normalisation.

\emph{Returning to the compact set.}
As in Lemma~\ref{returnlemma}, take a subsequential limit \(\Gamma\) of the laws of
\[
 \frac1H\sum_{t=1}^H\delta_{(T^t y_n,S_k^t z_n)}.
\]
Take simultaneous limits of the one or two original averaging laws used in the domination. We obtain \eqref{domrho} with a law in \(\M\) or a convex combination of two such laws. Each selected block has correlation at least \(\delta\), and at the selected shifts its nonconstant coefficients are within \(\epsilon+O_{k,\delta}(1/H)\) of \(C+F\) for one fixed finite rational set \(F\). Closed neighbourhoods give \eqref{goodrho} for the same empirical limits as before.

Two details ensure that the sufficiency proof of Theorem~\ref{fullcriterion} applies. First, all its full-measure conditions on \(y\) hold under the convex combination as well, since the empirical component of \(y\) is recovered from its orbit and each constituent law satisfies them. Second, the initial coefficients now have distance at most \(\epsilon\) from \(C\). In the case \(s=1\) their limit \((\theta,b)\) still belongs to \(C\) by compactness. Thus \eqref{lastavg} holds under almost every selected law, contradicting \eqref{goodrho} as before.
\end{proof}

\paragraph{Uniformity over the slope rules.}
For the family in Theorem~\ref{fixed} the qualitative conclusion holds with \(\sup_X\) for all three averages, including logarithmic windows. Indeed, from any putative counterexample extract \(F_i\to F\) uniformly by Arzelà--Ascoli. The fibres in the slope of \(C_F(0)\) are finite. Theorem~\ref{fixed} applied to the singleton family \(\{F\}\) gives iterated vanishing. Keeping the higher coefficients fixed and moving the slope by at most
\[
   \frac{\Delta_i+\sup_x\|F_i(x)-F(x)\|_\T}{|b|}
\]
places a point of \(C_{F_i}(\Delta_i)\) in \(C_F(0)\). Apply Theorem~\ref{vary}. This deduction is qualitative. The power bound for logarithmic averages in Theorem~\ref{fixed} is an iterated-limit estimate.

\subsection{When the ordinary null-set tests are automatic}\label{ordinarynull}
If every fibre in the linear coefficient is at most countable, then $\J(C)$ is empty and all the sets $Z_{s,b}$ for $s\ge2$ are empty by Fubini. Each $Z_{1,b}$ is at most countable. For each fixed frequency, \cite[Theorem 1.3]{MRT} gives zero linear response almost surely, by taking first the limit in $X$ and then in $H$. This also holds for a fixed periodic twist by finite Fourier expansion. Thus (iii) follows by countable union, giving ordinary cancellation without any ordinary two-point hypothesis. The same proof works if all fibres have measure zero and only the ones over rational tails are required to be countable.

For arbitrary null fibres one sufficient input for ordinary averages is
\begin{equation}\label{ordinaryinput}
 X^{-1}\sum_{n\le X}\lambda(n)\lambda(n+h)\longrightarrow0
 \qquad(h\ge1\ \text{fixed}).
\end{equation}

This is the separate two-point input in \cite[(13)]{Linear}. It follows from the estimate stated in \cite[Theorem~1.1]{OpenAI} by taking \((a_1,b_1)=(1,0)\), \((a_2,b_2)=(1,h)\), with determinant \(h\ne0\). We spell out exactly what depends on that input.

Under \eqref{ordinaryinput}, the spectral measure of \(f\) for any ordinary limit law is \(m\), also for dyadic intervals by subtraction. This measure is the mean of the component spectral measures, by their Fourier coefficients. For \(1\notin\J(C)\) the fixed Borel set \(Z_{1,b}+\Rat\) is null. Almost every component therefore assigns it zero spectral mass. By \eqref{spec} and finite Fourier expansion of the twist, test (iii) follows. In particular the ordinary averages vanish for \(D\times\T^{k-1}\) with \(m(D)=0\) under \eqref{ordinaryinput}. This use of the mean spectrum concerns degree one only. The higher-degree tests in (ii) remain in the general ordinary criterion.

Under the same input the second-moment proof at the end of Section~\ref{overlap} also gives the bound \(\sup_{F\in\mathcal F}\A_{H,k}(C_F(\Delta))\ll_{k,b,A,\tau} Y_\tau^{-\gamma}\) for the two ordinary averages in the Hölder case. Indeed all off-diagonal terms vanish at each fixed \(L\), by translation and dyadic subtraction. This gives no such power rate at a finite endpoint. Neither Theorem~\ref{vary} nor the tests in Theorem~\ref{fullcriterion} require \eqref{ordinaryinput}.

\section{Separating the tests by degree}\label{models}

For each \(s\) we give a stationary sign process in which just \(T_s\) is positive. The models obey all the division identities and have Lebesgue mean spectrum. We use the polynomial torus and dilations in the proof of Sawin's Theorem~3.1 \cite[\S3]{Sawin}, with conditional randomisation as in \cite[\S5.1]{Linear}. Fix $s\ge1$ and choose $Z_0,\dots,Z_s$ independently with Haar law. Adjoin an independent Haar origin $J$. Given these variables, let $X_j$ be independent signs with means
\[
 \cos(2\pi P_Z(j)),\qquad P_Z(j)=Z_0+Z_1j+\cdots+Z_sj^s .
\]
Translation of the coefficient vector is an integral triangular automorphism of the torus. Thus the law is stationary. Conditional on \(b\mid J\), division acts by
\[
   J\mapsto J/b,\qquad Z_i\mapsto b^i Z_i\quad(i>0),\qquad
   Z_0\mapsto Z_0+(1-\lambda(b))/4\pmod1 .
\]
The last shift multiplies the cosine by \(\lambda(b)\). The selected signs remain independent given the transformed parameters, since their conditional law depends only on these parameters. The joint law is preserved. The mean spectrum is $m$, since the off-diagonal correlations vanish by integration over $Z_0,Z_1$.

In this section \(\M\) consists of the single stationary law just constructed, so the stationary integral replaces the arithmetic \(\limsup_X\). For each fixed $k$, the conditionally independent centred noise contributes $o(1)$ to the maximum over $\T^k$, almost surely. To see this conditionally on $Z$, take a grid of mesh at most $H^{-i-1}$ in coordinate $i$, using $O_k(H^{k(k+3)/2})$ points in total. The error in the normalised sum is $O_k(H^{-1})$. At a fixed grid point Hoeffding's inequality bounds the tail of each part, real or imaginary, by \(O(\exp(-c\eps^2 H))\) for fixed \(\eps>0\). Sum over the grid and the lengths, apply Borel--Cantelli, then let \(\eps\) decrease to zero.

Only degree $s$ has a nonzero irrational leading response in the following sense. In degree $j<s$ the cosine splits into exponentials with leading coefficients $\pm Z_s$, irrational almost surely. Weyl's estimate forces uniform cancellation in the lower coefficients. In degree $j>s$, on any compact set of irrational leading coefficients the same conclusion follows from the inverse Weyl estimate by compactness. In degree \(s\) the unrestricted maximum over \(\T^s\) tends to \(1/2\) almost surely. Taking the phase $P_Z$ gives the lower bound, and the two exponentials cannot both have correlations bounded away from zero along a subsequence. Otherwise their two leading differences would have rational limits by the inverse Weyl estimate, contradicting irrationality of $2Z_s$. In particular $T_j=0$ for $j\ne s$, and $T_s\ge m(K_*)/2>0$.

For every positive-volume section $C_b$ of dimension $s$, the same model gives a lower limit of the expected maximum at least $m_s(C_b)/(2\sqrt q)$. In fact choose $\ell$ by the Parseval identity in Section~\ref{besttail}. With probability $m_s(C_b)$, the initial coefficients $(Z_1+\ell/q,Z_2,\ldots,Z_s)$ belong to that section. Add the prescribed tail $b$. The positive exponential in the cosine contributes one half of the corresponding complete average, and the negative one vanishes by irrationality on progressions. Thus every index in the criterion can be needed, even under the division identities and a Lebesgue mean spectrum.

\subsection{Sharpness for a prescribed tail}
\begin{prop}\label{sharp}
For the degree-\(s\) sign model above and \(C=\T^s\times\{b\}\), the maximum tends to \(G_s(b)/2\) almost surely and \(B_s=1/2\). Thus the factor in \eqref{lowerstrong} is best possible for these models. In degree two for a reduced \(a/q\) the factor is
\[
 G_1(a/q)=\sqrt{\gcd(2,q)/q}.
\]
\end{prop}
\begin{proof}
For the model the full degree-$s$ maximum tends to $1/2$ as shown above. On the probability-one set where \eqref{simult} holds for the ergodic component of the sign process, apply it to the realised value \(Z_s\). This is legitimate even if the sign process does not determine \(Z_s\), since the bound holds simultaneously for every frequency. Matching \(P_Z\) now gives \(b_s(\xi)\ge1/2\) almost surely. The full maximum gives the reverse bound after integration, hence \(B_s=1/2\).

Now prescribe $b$. Taking the first $s$ coefficients equal to $(Z_1,\ldots,Z_s)+r$ for a maximising $r$ gives $G_s(b)/2$ in the limit, since the opposite exponential vanishes on progressions. For the upper bound at most one exponential contributes along any converging subsequence of the two correlations, by irrationality of $2Z_s$. For a nonzero contribution apply (a) to its phase. After a further subsequence its first $s$ nonconstant coefficients are $r_j+H^{-j}(u_j+o(1))$ modulo one with $r_j$ rational and $u_j$ real. Its tail is $b$, taking conjugates if needed. Splitting into residue classes and using Riemann sums gives limiting modulus
\[
 |[e(B_b+P_r)]|\cdot\left|\int_0^1e\left(\sum_{j=1}^s u_j x^j\right)\dd x\right|\le G_s(b).
\]
The cosine factor is $1/2$ and the centred noise is negligible.

Finally shift the complete average for \(ah^2/q+rh\) by \(q\). The average is multiplied by \(e(qr)\), so a nonzero value requires \(r=\ell/q\) modulo one. Writing \(t\) for the difference between the two summation variables gives
\begin{align*}
 \left|\frac1q\sum_{h\bmod q}e\left(\frac{ah^2+\ell h}{q}\right)\right|^2
 &=\frac1q\sum_{t\bmod q} e\left(\frac{at^2+\ell t}{q}\right)
   \frac1q\sum_{j\bmod q} e\left(\frac{2atj}{q}\right)\\
 &=\frac1q\sum_{\substack{t\bmod q\\ q\mid 2t}}
 e\left(\frac{at^2+\ell t}{q}\right).
\end{align*}
For odd \(q\) only zero remains, giving \(1/q\). For even \(q\) the term at \(t=q/2\) gives the square \((1+(-1)^{a q/2+\ell})/q\). Choose the parity of \(\ell\) to obtain \(2/q\).
\end{proof}

For example, \(h^2/2-h/2\) is integer-valued, so fixing the quadratic coefficient at \(1/2\) costs nothing if the slope is free. At \(1/3\) the factor is \(1/\sqrt3\). Both horizontal circles test the same vanishing statement, although their quantitative costs differ. The sharpness assertion concerns the sign models. The optimal arithmetic factor for \(\lambda\), like unrestricted local Fourier uniformity, remains open.

\paragraph{AI assistance.}
OpenAI language models, including ChatGPT and Codex, assisted with the mathematical arguments, examples, comparison with earlier work and preparation of the manuscript. Codex also ran finite checks of coefficient identities, prime restriction, interpolation, closed walks, averaging weights and complete sums. These checks cover finite instances only. The proofs have not been formally verified.

\clearpage
\pdfbookmark[1]{References}{biblist}
\end{document}